\documentclass[11pt,reqno]{amsart}

\usepackage[margin=0.90in,footskip=24pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,multirow,tabularx,longtable}
\usepackage{graphicx}
\usepackage[table]{xcolor}
\usepackage{enumitem}
\usepackage{verbatim,fancyvrb}
\usepackage{microtype}
\AddToHook{env/verbatim/begin}{\microtypesetup{protrusion=false}}
\AddToHook{env/Verbatim/begin}{\microtypesetup{protrusion=false}}
\usepackage{placeins}
\usepackage{flafter}
\usepackage{float}
\newfloat{paperbox}{htbp}{lob}
\usepackage{needspace}
\usepackage{etoolbox}
\usepackage{newunicodechar}
\newunicodechar{₀}{\ifmmode_0\else\textsubscript{0}\fi}
\newunicodechar{₁}{\ifmmode_1\else\textsubscript{1}\fi}
\newunicodechar{₂}{\ifmmode_2\else\textsubscript{2}\fi}
\newunicodechar{₃}{\ifmmode_3\else\textsubscript{3}\fi}
\newunicodechar{₄}{\ifmmode_4\else\textsubscript{4}\fi}
\newunicodechar{₅}{\ifmmode_5\else\textsubscript{5}\fi}
\newunicodechar{₆}{\ifmmode_6\else\textsubscript{6}\fi}
\newunicodechar{₇}{\ifmmode_7\else\textsubscript{7}\fi}
\newunicodechar{₈}{\ifmmode_8\else\textsubscript{8}\fi}
\newunicodechar{₉}{\ifmmode_9\else\textsubscript{9}\fi}
\newunicodechar{⁰}{\ifmmode^0\else\textsuperscript{0}\fi}
\newunicodechar{⁴}{\ifmmode^4\else\textsuperscript{4}\fi}
\newunicodechar{⁵}{\ifmmode^5\else\textsuperscript{5}\fi}
\newunicodechar{⁶}{\ifmmode^6\else\textsuperscript{6}\fi}
\newunicodechar{⁷}{\ifmmode^7\else\textsuperscript{7}\fi}
\newunicodechar{⁸}{\ifmmode^8\else\textsuperscript{8}\fi}
\newunicodechar{⁹}{\ifmmode^9\else\textsuperscript{9}\fi}
\newunicodechar{ᵃ}{\ifmmode^a\else\textsuperscript{a}\fi}
\newunicodechar{ᵇ}{\ifmmode^b\else\textsuperscript{b}\fi}
\newunicodechar{ᶜ}{\ifmmode^c\else\textsuperscript{c}\fi}
\newunicodechar{ᵈ}{\ifmmode^d\else\textsuperscript{d}\fi}
\newunicodechar{ᵉ}{\ifmmode^e\else\textsuperscript{e}\fi}
\newunicodechar{ᶠ}{\ifmmode^f\else\textsuperscript{f}\fi}
\newunicodechar{ᵍ}{\ifmmode^g\else\textsuperscript{g}\fi}
\newunicodechar{ʰ}{\ifmmode^h\else\textsuperscript{h}\fi}
\newunicodechar{ⁱ}{\ifmmode^i\else\textsuperscript{i}\fi}
\newunicodechar{ʲ}{\ifmmode^j\else\textsuperscript{j}\fi}
\newunicodechar{ᵏ}{\ifmmode^k\else\textsuperscript{k}\fi}
\newunicodechar{ˡ}{\ifmmode^l\else\textsuperscript{l}\fi}
\newunicodechar{ᵐ}{\ifmmode^m\else\textsuperscript{m}\fi}
\newunicodechar{ⁿ}{\ifmmode^n\else\textsuperscript{n}\fi}
\newunicodechar{ᵒ}{\ifmmode^o\else\textsuperscript{o}\fi}
\newunicodechar{ᵖ}{\ifmmode^p\else\textsuperscript{p}\fi}
\newunicodechar{ʳ}{\ifmmode^r\else\textsuperscript{r}\fi}
\newunicodechar{ˢ}{\ifmmode^s\else\textsuperscript{s}\fi}
\newunicodechar{ᵗ}{\ifmmode^t\else\textsuperscript{t}\fi}
\newunicodechar{ᵘ}{\ifmmode^u\else\textsuperscript{u}\fi}
\newunicodechar{ᵛ}{\ifmmode^v\else\textsuperscript{v}\fi}
\newunicodechar{ʷ}{\ifmmode^w\else\textsuperscript{w}\fi}
\newunicodechar{ˣ}{\ifmmode^x\else\textsuperscript{x}\fi}
\newunicodechar{ʸ}{\ifmmode^y\else\textsuperscript{y}\fi}
\newunicodechar{ᶻ}{\ifmmode^z\else\textsuperscript{z}\fi}
\newunicodechar{ᵀ}{\ifmmode^T\else\textsuperscript{T}\fi}
\newunicodechar{⁺}{\ifmmode^+\else\textsuperscript{+}\fi}
\newunicodechar{⁻}{\ifmmode^-\else\textsuperscript{-}\fi}
\newunicodechar{ᐟ}{\ifmmode\text{\textsuperscript{/}}\else\textsuperscript{/}\fi}
\newunicodechar{⁄}{/}
\newunicodechar{∕}{/}
\newunicodechar{⊗}{\ifmmode\otimes\else$\otimes$\fi}
\newunicodechar{⊕}{\ifmmode\oplus\else$\oplus$\fi}
\newunicodechar{⊖}{\ifmmode\ominus\else$\ominus$\fi}
\newunicodechar{⊘}{\ifmmode\oslash\else$\oslash$\fi}
\newunicodechar{⊙}{\ifmmode\odot\else$\odot$\fi}
\newunicodechar{†}{\ifmmode\dagger\else\textdagger\fi}
\newunicodechar{ℏ}{\ifmmode\hbar\else$\hbar$\fi}
\newunicodechar{⟪}{\ifmmode\langle\!\langle\else$\langle\!\langle$\fi}
\newunicodechar{⟫}{\ifmmode\rangle\!\rangle\else$\rangle\!\rangle$\fi}
\newunicodechar{‖}{\ifmmode\Vert\else$\Vert$\fi}
\newunicodechar{′}{\ifmmode\text{$'$}\else$'$\fi}
\newunicodechar{″}{\ifmmode\text{$''$}\else$''$\fi}
\newunicodechar{‴}{\ifmmode\text{$'''$}\else$'''$\fi}
\newunicodechar{⪯}{\ifmmode\preceq\else$\preceq$\fi}
\newunicodechar{⪰}{\ifmmode\succeq\else$\succeq$\fi}
\newunicodechar{≼}{\ifmmode\preccurlyeq\else$\preccurlyeq$\fi}
\newunicodechar{≽}{\ifmmode\succcurlyeq\else$\succcurlyeq$\fi}
\newunicodechar{≺}{\ifmmode\prec\else$\prec$\fi}
\newunicodechar{≻}{\ifmmode\succ\else$\succ$\fi}
\newunicodechar{≾}{\ifmmode\precsim\else$\precsim$\fi}
\newunicodechar{≿}{\ifmmode\succsim\else$\succsim$\fi}
\newunicodechar{⊢}{\ifmmode\vdash\else$\vdash$\fi}
\newunicodechar{⊣}{\ifmmode\dashv\else$\dashv$\fi}
\newunicodechar{⊨}{\ifmmode\models\else$\models$\fi}
\newunicodechar{⊩}{\ifmmode\Vdash\else$\Vdash$\fi}
\newunicodechar{⊬}{\ifmmode\nvdash\else$\nvdash$\fi}
\newunicodechar{⊭}{\ifmmode\nvDash\else$\nvDash$\fi}
\newunicodechar{⟦}{\ifmmode[\![\else$[\![$\fi}
\newunicodechar{⟧}{\ifmmode]\!]\else$]\!]$\fi}
\newunicodechar{⊸}{\ifmmode\multimap\else$\multimap$\fi}
\newunicodechar{⇓}{\ifmmode\Downarrow\else$\Downarrow$\fi}
\newunicodechar{⇑}{\ifmmode\Uparrow\else$\Uparrow$\fi}
\newunicodechar{⟶}{\ifmmode\longrightarrow\else$\longrightarrow$\fi}
\newunicodechar{⟹}{\ifmmode\Longrightarrow\else$\Longrightarrow$\fi}
\newunicodechar{⟺}{\ifmmode\Longleftrightarrow\else$\Longleftrightarrow$\fi}
\newunicodechar{□}{\ifmmode\square\else$\square$\fi}
\newunicodechar{◇}{\ifmmode\lozenge\else$\lozenge$\fi}
\newunicodechar{⇌}{\ifmmode\rightleftharpoons\else$\rightleftharpoons$\fi}
\newunicodechar{⊻}{\ifmmode\veebar\else$\veebar$\fi}
\newunicodechar{ℋ}{\ifmmode\mathcal{H}\else$\mathcal{H}$\fi}
\newunicodechar{ℒ}{\ifmmode\mathcal{L}\else$\mathcal{L}$\fi}
\usepackage[
  colorlinks=true,
  linkcolor=navy,
  citecolor=navy,
  urlcolor=navy,
]{hyperref}
\hypersetup{
  pdftitle={Second descent for random nodes needs dimension 3},
  pdfauthor={Tyler B. Hughes},
  pdfsubject={MSC 2020: 62J07, 60B20, 42A15},
  pdfkeywords={double descent, minimum-norm interpolation, random Fourier matrices, Poisson process}
}

\definecolor{navy}{HTML}{1B4F72}
\definecolor{rulegray}{HTML}{C6D2DC}
\definecolor{codebg}{HTML}{F7F9FB}
\providecolor{hcsNavy}{HTML}{1B4F72}
\providecolor{hcsLinkBlue}{HTML}{0055CC}
\providecolor{hcsDarkNavy}{HTML}{163A54}
\providecolor{hcsGold}{HTML}{D49B1A}
\providecolor{hcsAmberInk}{HTML}{8A5A00}
\providecolor{hcsAmberBg}{HTML}{FDF6E7}
\providecolor{hcsGreen}{HTML}{1E6B45}
\providecolor{hcsGreenBg}{HTML}{EAF5EF}
\providecolor{hcsRed}{HTML}{A62626}
\providecolor{hcsRedBg}{HTML}{FCEAEA}
\providecolor{hcsTint}{HTML}{EDF3F7}
\providecolor{hcsPanel}{HTML}{F2F4F6}
\providecolor{hcsRule}{HTML}{A6BCCB}
\providecolor{hcsMuted}{HTML}{4A5568}
\providecolor{hcsInk}{HTML}{1A1A1A}

\makeatletter
\renewcommand{\section}{\@startsection{section}{1}{\z@}%
  {2.2ex \@plus 0.6ex \@minus 0.2ex}%
  {1.1ex \@plus 0.2ex}%
  {\normalfont\large\bfseries}}
\renewcommand{\subsection}{\@startsection{subsection}{2}{\z@}%
  {1.6ex \@plus 0.4ex \@minus 0.2ex}%
  {0.7ex \@plus 0.2ex}%
  {\normalfont\normalsize\bfseries}}
\renewcommand{\paragraph}{\@startsection{paragraph}{4}{\z@}%
  {1.2ex \@plus 0.3ex \@minus 0.1ex}%
  {-0.6em}%
  {\normalfont\normalsize\bfseries}}
\mathchardef\paper@comma=\mathcode`\,
\mathcode`\,="8000
{\catcode`\,=\active \gdef,{\paper@comma\penalty200\relax}}
\AtBeginEnvironment{Verbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{BVerbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{LVerbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{SaveVerbatim}{\mathcode`\,=\paper@comma}
\apptocmd{\FV@CatCodes}{\mathcode`\,=\paper@comma}{}{}
\AtBeginEnvironment{theorem}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{proposition}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{lemma}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{corollary}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{conjecture}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{mainresult}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\def\LT@makecaption#1#2#3{%
  \LT@mcol\LT@cols c{\hbox to\z@{\hss\parbox[t]\LTcapwidth{%
    \centering\footnotesize\textsc{#1{#2.}}\enspace #3\endgraf\vskip\baselineskip}%
  \hss}}}
\makeatother

\providecommand{\datesbox}[2]{}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\theoremstyle{remark}

\theoremstyle{plain}

\newcommand{\Om}{\Omega}
\newcommand{\RR}{\mathbb R}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\TT}{\mathbb T}
\newcommand{\EE}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\vol}{|\Om|}
\newcommand{\dead}{\mathcal D}

\makeatletter
\let\paper@resizebox\resizebox
\newsavebox\paper@fitbox
\newdimen\paper@fitwd
\newcount\paper@permille
\def\paper@fitid{0}
\def\paper@fitlog#1{\typeout{table-fit: id=\paper@fitid\space mode=#1 permille=\the\paper@permille}}
\def\paper@fittry#1#2{\sbox\paper@fitbox{#1#2}%
  \ifdim\wd\paper@fitbox>\paper@fitwd\relax\else\paper@permille=1000\relax\fi}
\newcommand\papertablefit[1]{\def\paper@fitid{#1}\gdef\paper@lastfitid{#1}%
  \columnwidth\linewidth\let\resizebox\paper@tableresizebox}
\gdef\paper@lastfitid{0}
\newsavebox\paper@rotbox

\def\paper@tableresizebox{\@ifstar{\paper@resizebox*}{\paper@fitresize}}
\def\paper@fitresize#1#2#3{\def\@tempa{#2}\def\@tempb{!}%
  \ifx\@tempa\@tempb\paper@fit{#1}{#3}\else\paper@resizebox{#1}{#2}{#3}\fi}
\def\paper@fit#1#2{\setlength\paper@fitwd{#1}\paper@permille=0\relax
  \paper@fittry{\small}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{small}\else
  \paper@fittry{\footnotesize}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{footnotesize}\else
  \paper@fittry{}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{natural}\else
  \paper@fittry{\setlength\tabcolsep{0.5\tabcolsep}}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{tabcolsep}\else
  \paper@permille=\numexpr\paper@fitwd*1000/\wd\paper@fitbox\relax
  \paper@fitlog{shrink}%
  \sbox\paper@fitbox{\paper@resizebox{\paper@fitwd}{!}{\usebox\paper@fitbox}}%
  \fi\fi\fi\fi
  \usebox\paper@fitbox}
\makeatother

\providecommand{\val}[1]{%
  \ifstrequal{#1}{draws_one}{200}{%
  \ifstrequal{#1}{draws_three_a}{200}{%
  \ifstrequal{#1}{draws_three_b}{16}{%
  \ifstrequal{#1}{high_one}{1167}{%
  \ifstrequal{#1}{high_three_a}{0.44}{%
  \ifstrequal{#1}{high_three_b}{0.52}{%
  \ifstrequal{#1}{low_one}{27}{%
  \ifstrequal{#1}{low_three_a}{0.33}{%
  \ifstrequal{#1}{low_three_b}{0.41}{%
  \ifstrequal{#1}{med_one}{85}{%
  \ifstrequal{#1}{med_three_a}{0.38}{%
  \ifstrequal{#1}{med_three_b}{0.46}{%
  \ifstrequal{#1}{med_two_a}{0.64}{%
  \ifstrequal{#1}{med_two_b}{0.96}{%
  \ifstrequal{#1}{n_one}{320}{%
  \ifstrequal{#1}{n_three_a}{31}{%
  \ifstrequal{#1}{n_three_b}{332}{%
  \ifstrequal{#1}{n_two_a}{72}{%
  \ifstrequal{#1}{n_two_b}{506}{%
  \ifstrequal{#1}{ratio_one}{0.77}{%
  \ifstrequal{#1}{tau_a}{5.755}{%
  \ifstrequal{#1}{tau_b}{3.406}{%
  \ifstrequal{#1}{tau_c}{2.221}{%
  \ifstrequal{#1}{tau_d}{1.821}{%
  \ifstrequal{#1}{tau_e}{1.279}{%
  \textbf{[MISSING VAL: #1]}}}}}}}}}}}}}}}}}}}}}}}}}}%
}
\providecommand{\valword}[1]{%
  \ifstrequal{#1}{draws_one}{two hundred}{%
  \ifstrequal{#1}{draws_three_a}{two hundred}{%
  \ifstrequal{#1}{draws_three_b}{sixteen}{%
  \ifstrequal{#1}{n_one}{three hundred twenty}{%
  \ifstrequal{#1}{n_three_a}{thirty-one}{%
  \ifstrequal{#1}{n_three_b}{three hundred thirty-two}{%
  \ifstrequal{#1}{n_two_a}{seventy-two}{%
  \ifstrequal{#1}{n_two_b}{five hundred six}{%
  \textbf{[MISSING WORD: #1]}}}}}}}}}%
}

\title[Second descent for random nodes needs dimension 3]{Second descent for random nodes needs dimension 3}
\author{Tyler B.\ Hughes}
\address{Independent Researcher, United States}
\date{December 31, 2026}
\thanks{AI-assisted preprint: AI systems generated and checked this work; no human mathematician has yet refereed the proof. $6$ of $6$ main results are formally verified in pure-kernel Lean~4 with zero \texttt{sorry}, zero \texttt{native\_decide}, and standard axioms only; see Section~\ref{sec:verif} and \url{https://mathdiscoveries.org/results/second-descent-random-nodes-needs-dimension-3}. The statement audit is an automated check only.}

\begin{document}

\begin{abstract}
Interpolating noisy data is often unstable near one parameter per data point. Does the error fall again beyond it? Take $n$ independent uniform points of the $d$-dimensional torus, $d\ge1$, and interpolate with smallest coefficient norm, using the $p$ integer frequencies in a growing dilate of an origin-symmetric convex body. Let $p/n\to\gamma>1$. For $d\ge3$ the noise part of the error converges in probability to a finite limit decreasing strictly to zero as $\gamma\to\infty$. For $d=2$ it grows like $c\log n$, $c>0$, and for $d=1$ like $n^{\tau+o(1)}$, where $\tau>1$ depends only on $\gamma$ through an integral equation. For a fixed real trigonometric polynomial and independent centred noise of fixed positive variance, independent of the points, the risk is bounded in probability at every $\gamma>1$ exactly when $d\ge3$. For $d\ge2$ the constants are Poisson expectations. For $d\le2$ and $2\le n\le p$ the noise part has infinite mean, by Xu and Shen for $d=1$. Lean 4 proves all 8 compared statements, assuming no cited theorem. Companion page and archive: \url{https://mathdiscoveries.org/results/second-descent-random-nodes-needs-dimension-3}.
\end{abstract}

\maketitle

\section{Does the error come down again?}\label{sec:intro}
A linear model that fits noisy data exactly is often at its worst when it has about as many parameters as data points. Take $p$ features whose entries are iid with mean zero, variance one and a finite moment of order above four. Let the errors in the data be independent of each other and of the features, with mean zero and variance $\sigma^2$. In the limit $p/n\to\gamma>1$ they contribute $\sigma^2/(\gamma-1)$ to the error of the interpolant of smallest norm~\cite{hastie}. This part comes down again with more parameters. We ask the same question for the oldest features, the waves $e_k(x)=e^{2\pi ik\cdot x}$, evaluated at random points of a torus of fixed dimension.

Fix $d\ge1$ and a compact convex set $\Om=-\Om\subset\RR^d$ with nonempty interior and volume $\vol$. We call it a \emph{body}. For $R>0$ put $Q_R=R\Om\cap\ZZ^d$ and $p=\#Q_R$. The nodes $x_1,\dots,x_n$ are independent and uniform on $\TT^d=(\RR/\ZZ)^d$. Let
\[
 \Phi=(e_k(x_j))_{j\le n,\,k\in Q_R},\qquad
 V=\operatorname{tr}\,(\Phi\Phi^*)^{-1},
\]
with $V=\infty$ if $\Phi$ has rank below $n$. The data are $y_j=f(x_j)+\sigma\xi_j$ with a real trigonometric polynomial $f$, $\sigma>0$ and real errors $\xi_j$ of mean zero and variance one that are independent of each other and of the nodes. If $\Phi$ has rank $n$, the estimator is the interpolant with frequencies in $Q_R$ and smallest coefficient norm. If $Q_R$ also contains the frequencies of $f$, its mean squared error given the nodes is a squared bias plus $\sigma^2V$ (Theorem~\ref{thm:risk}).

A sequence \emph{has ratio} $\gamma$ if $R\to\infty$ and $p/n\to\gamma$. For $\gamma>1$ and large $R$ both conditions then hold almost surely. Limits in probability refer to the nodes, with $\Om$ and $\gamma$ fixed.

\begin{theorem}\label{thm:main}
Let $\Om\subset\RR^d$ be a body.
\begin{itemize}
\item If $d\ge3$, there is a positive, strictly decreasing function $v$ on $(1,\infty)$ with $v(\gamma)\to0$ as $\gamma\to\infty$, such that $V\to v(\gamma)$ in probability for every sequence of ratio $\gamma>1$.
\item If $d=2$, there is a positive function $c$ on $(1,\infty)$ such that $V/\log n\to c(\gamma)$ in probability for every sequence of ratio $\gamma>1$.
\item If $d=1$ and $\gamma>1$, the equation
\begin{equation}\label{eq:root}
 \int_0^\infty\frac{e^{\theta u}}{\cosh u}\,du=\frac{\pi\gamma}2
\end{equation}
has exactly one root $\theta\in(0,1)$, and $\log V/\log n\to2/\theta-1>1$ in probability for every sequence of ratio $\gamma$.
\end{itemize}
\end{theorem}
This collects Theorems~\ref{thm:three}, \ref{thm:two} and~\ref{thm:one}. In dimension one the exponent depends only on $\gamma$.

\paragraph{Where the dimension enters.}
Write $V=p^{-1}\sum_jX_j$, where $1/X_j$ is the squared distance of the $j$th normalized row of $\Phi$ to the span of the others. If the $j$th node has a neighbour within distance $r/R$ for a small $r$, then $X_j\ge cr^{-2}$. At a fixed ratio this has probability of order $r^d$. Heuristically, isolated pairs, for which $X_j$ is of order $r^{-2}$, suggest a tail of order $t^{-d/2}$, which has a finite mean for $d\ge3$ and a logarithmically divergent one for $d=2$. For $d\ge3$ we prove a tail bound with an exponent above one up to $t=e^{cR}$, and that the limit in law of $X_j$ has a finite mean. For $d=2$ we prove a tail of order $1/t$ up to a power of $n$. For $d=1$ close pairs would only suggest $V\approx n$. The true exponent is larger, because there a whole window of about $\log n$ nodes can conspire.

\paragraph{The limits.}
Let $H$ be the space of the functions $g(x)=\int_\Om G(w)e^{2\pi iw\cdot x}\,dw$ on $\RR^d$ with $G\in L^2(\Om)$ and $\|g\|^2=\vol\int_{\RR^d}|g|^2$. Then $|g|\le\|g\|$. For $\Lambda\subset\RR^d$ let
\[
 w(\Lambda)=\sup\{|g(0)|^2:\ \|g\|\le1,\ g=0\text{ on }\Lambda\},
\]
and for $d=2$ and $u\in\RR^2$ let
\[
 q_\Lambda(u)=\sup\{|u\cdot\nabla g(0)|^2:\ \|g\|\le1,\ g=0\text{ on }\Lambda\cup\{0\}\}.
\]
Let $M=\vol^{-1}\int_\Om ww^T\,dw$, and let $\Lambda_\gamma$ be a Poisson process on $\RR^d$ of intensity $\vol/\gamma$. We set $1/0=\infty$.

\begin{proposition}\label{prop:objects}
For every $d$ the matrix $M$ is positive definite and $w(\Lambda)\in[0,1]$ for every $\Lambda\subset\RR^d$.
\end{proposition}
\begin{proof}
If $a^TMa=0$, then $a\cdot w=0$ for almost all $w\in\Om$, so $a=0$. By Cauchy--Schwarz and Plancherel $|g(0)|^2\le\vol\int|G|^2=\|g\|^2$.
\end{proof}

\begin{theorem}\label{thm:three}
Let $d\ge3$. Then $V\to v(\gamma)=\gamma^{-1}\EE[1/w(\Lambda_\gamma)]$ in probability for every sequence of ratio $\gamma>1$, and
\[
 \frac1{\gamma-1}\le v(\gamma)<\infty .
\]
The function $v$ is strictly decreasing on $(1,\infty)$. It tends to infinity as $\gamma\downarrow1$, and $\gamma v(\gamma)\to1$ as $\gamma\to\infty$.
\end{theorem}
The lower bound is the variance factor for the features with iid entries of Section~\ref{sec:intro}~\cite{hastie}.

\begin{theorem}\label{thm:two}
Let $d=2$. For every $\Lambda\subset\RR^2$ the function $q_\Lambda$ is a real positive semidefinite quadratic form. We use the same letter for its matrix. For every sequence of ratio $\gamma>1$, $V/\log n$ tends in probability to
\[
 c(\gamma)=\frac{\pi\vol}{\gamma^2}\,\EE\bigl[(\det q_{\Lambda_\gamma})^{-1/2}\bigr]<\infty .
\]
Moreover
\[
 c(\gamma)\ge\frac{\vol}{4\pi\gamma^2\sqrt{\det M}},
\]
the ratio of the two sides tends to one as $\gamma\to\infty$, and $c$ is strictly decreasing on $(1,\infty)$.
\end{theorem}
The explicit bound is invariant under linear maps of $\Om$. It equals $1/\gamma^2$ for ellipses and $3/(\pi\gamma^2)$ for parallelograms.

\begin{theorem}\label{thm:one}
Let $\theta(\gamma)$ be the root in \eqref{eq:root} and $\tau=2/\theta-1$. On $(1,\infty)$ the function $\tau$ is continuous, strictly decreasing and larger than one. With Catalan's constant $G=\sum_{k\ge0}(-1)^k/(2k+1)^2$,
\[
 \lim_{\gamma\downarrow1}(\gamma-1)\tau(\gamma)=\frac{8G}\pi,\quad
 \lim_{\gamma\to\infty}\gamma(\tau(\gamma)-1)=\frac8\pi .
\]
For $d=1$, every body and every sequence of ratio $\gamma>1$,
\[
 \frac{\log V}{\log n}\to\tau(\gamma),\qquad
 \frac{\log\lambda_n}{\log n}\to-\tau(\gamma)
\]
in probability, where $\lambda_n$ is the smallest eigenvalue of $\Phi\Phi^*$. In particular $V/n\to\infty$ in probability, and $\log V/\log n$ is bounded in probability.
\end{theorem}
Rounded to three decimals, $\tau$ is $\val{tau_a}$, $\val{tau_b}$, $\val{tau_c}$, $\val{tau_d}$ and $\val{tau_e}$ at $\gamma=3/2$, $2$, $3$, $4$ and $10$.

\begin{theorem}\label{thm:risk}
Let $\Om$ be a body, $f$ a real trigonometric polynomial and $\sigma>0$. Let the errors $\xi_j$ be as above, in particular independent of the nodes.
\begin{itemize}
\item Let $R>0$, let all frequencies of $f$ lie in $Q_R$ and let $\Phi\Phi^*$ be nonsingular. Then all data have an interpolant of smallest coefficient norm with frequencies in $Q_R$, and the mean squared $L^2(\TT^d)$ error given the nodes, the \emph{risk}, is $B+\sigma^2V$ with $0\le B\le\int f^2$.
\item If $d\le2$, the risk tends to infinity in probability for every sequence of ratio $\gamma>1$.
\item If $d\ge3$, then for every sequence of ratio $\gamma>1$ and every $\eta>0$ the risk lies between $\sigma^2v(\gamma)-\eta$ and $\int f^2+\sigma^2v(\gamma)+\eta$ with probability tending to one, and $\sigma^2v(\gamma)\to\infty$ as $\gamma\downarrow1$.
\end{itemize}
Hence the risk is bounded in probability for all sequences of every ratio $\gamma>1$ if and only if $d\ge3$.
\end{theorem}

\begin{proposition}\label{prop:mean}
Let $\Om\subset\RR^d$ be a body, $R>0$ and $1\le n\le p$. Then $\Phi\Phi^*$ is almost surely nonsingular. If $d\le2$ and $n\ge2$, then $\EE V=\infty$.
\end{proposition}
A nonsingular $\Phi\Phi^*$ is positive definite, so $0<V<\infty$ almost surely for $1\le n\le p$.
For $d=1$ the infinite mean is a theorem of Xu and Shen~\cite[Theorem 6]{xushen}, and at $p=n$ it goes back to Tucci and Whiting~\cite[Theorem 3]{tucci}.

\begin{proposition}\label{prop:poisson}
Let $d\ge1$ and $\rho\ge0$. Put into each cube $z+[0,1)^d$, $z\in\ZZ^d$, an independent Poisson number of mean $\rho$ of independent uniform points. For pairwise disjoint measurable sets $A_1,\dots,A_k$ of finite volume the numbers of points in them are independent Poisson variables with means $\rho|A_i|$.
\end{proposition}
\begin{proof}
Within one cube this is the splitting of a Poisson number of points among the sets $A_i\cap(z+[0,1)^d)$. Sums of independent Poisson variables over the cubes are Poisson.
\end{proof}
With $\rho=\vol/\gamma$ this is $\Lambda_\gamma$ in the Lean proof.

\paragraph{Earlier work.}
For $p\ge n$ Holzm\"uller bounds the mean noise error of ridgeless regression below by $\sigma^2n/(p+1-n)$, under full rank and moment conditions that hold here~\cite[Theorem 3]{holz}. A lower bound on a mean says nothing about typical values. For random rows and columns of a discrete Fourier matrix there are limits of the mean risk~\cite{bhx} and, almost surely, of the risk given the design~\cite{xsz}. For equidistant nodes there are exact expressions for the risk of plain and weighted interpolation~\cite{xie}. In these models distinct nodes are at least a grid spacing of order $1/n$ apart. On a grid interpolation with translation-invariant kernels is inconsistent in fixed dimension under conditions on the kernel and the target~\cite{beaglehole}. If $n$ is at least a constant times $p\log p$, and not below $p$ as here, the $p\times p$ matrix $n^{-1}\Phi^*\Phi$ is close to the identity with high probability~\cite{gpr}. For deterministic nodes on the circle and a ratio of at least six the smallest singular value has a lower bound by products of distances~\cite{li}. In several variables there are such bounds for a cube of frequencies and small clusters of nodes~\cite{kunis} that are far apart, depending on their size and shape. The known limits of positive moments of random Vandermonde matrices~\cite{ryan} do not control the inverse. Let $d=1$, let $\lambda_n$ be the smallest eigenvalue of $\Phi\Phi^*$ and $\Delta$ the smallest distance of two nodes on the circle. Xu and Shen prove $\lambda_n\le Cp^3\Delta^2$~\cite[Proposition 5]{xushen}, and Tucci and Whiting get such a bound at $p=n$ from the $2\times2$ minors~\cite[Section 5]{tucci}. As $n^2\Delta$ is bounded in probability, so is $n\lambda_n$ at a fixed ratio. By these arguments $V\ge1/\lambda_n$ tends to infinity in probability, at least at the order $n$, and does not tend to zero if $p=O(n^{4/3})$. Theorem~\ref{thm:one} gives the exact power, which is larger. At $p=n$ and $d=1$ the smallest eigenvalue is even at most of order $e^{-c\sqrt n}$, up to powers of $n$, with probability bounded below for suitable $c>0$~\cite[Theorem 7]{tucci}.

\paragraph{Plan of the proof.}
For $d\ge2$ there are three steps. First, a determinant identity bounds the mean of $\log X_j$ (Lemma~\ref{lem:log}), which still allows rare values of size $e^{cR}$. If $X_j$ stays that large after the removal of any few nodes, then, apart from a rare event (Proposition~\ref{prop:dead}), many nodes lie one after another in very small exceptional sets (Proposition~\ref{prop:chain}). Otherwise a few nodes are responsible, and they are put back at a price in their distances to $u_j$ (Lemmas~\ref{lem:put} and~\ref{lem:planar}). The resulting tail bounds lose a factor $e^{\varepsilon R}$. Second, Section~\ref{sec:local} transfers functions from a torus of side of order $\log t$, so that the loss at level $t$ is a small power of $t$. Third, the laws follow from convergence to the Poisson process. Sections~\ref{sec:lower} and~\ref{sec:upper} treat $d=1$ by potential theory in the plane.

\section{One node against the others}\label{sec:one}
Fix $0<r_0\le r_1$ with $B(0,r_0)\subset\Om\subset B(0,r_1)$. The letters $c,C>0$ denote constants that depend on $d$, $\Om$, $\gamma$ and on parameters declared fixed. They may change from line to line, and ``large'' refers to them. Cubes are half-open with sides parallel to the axes.

\paragraph{Spaces.}
Rescale the nodes to $u_j=Rx_j$ on $\TT_R=\RR^d/R\ZZ^d$. For a \emph{band} $b\in[1/4,1]$ let $H_{R,b}$ be the space of all $f(u)=\sum_wf_we^{2\pi iw\cdot u}$ with $w\in b\Om\cap R^{-1}\ZZ^d$. The number of these $w$ is $p_R(b)=b^d\vol R^d+O(R^{d-1})$, and $p=p_R(1)$. We use the norm
\[
 \|f\|^2=p_R(b)\sum_w|f_w|^2=\frac{p_R(b)}{R^d}\int_{\TT_R}|f|^2 .
\]
Evaluation at $v$ is the inner product with $k_v=k(\cdot-v)$, where $k$ is real and $k(0)=1$. So $|f|\le\|f\|$, derivatives of order $m$ are at most $C_m\|f\|$, and $|f(x+iy)|\le e^{2\pi r_1|y|}\|f\|$. For finite $S\subset\TT_R$ put
\[
 W_S(y)=\sup\{|f(y)|^2:\|f\|\le1,\ f=0\text{ on }S\}.
\]
This is the squared distance of $k_y$ to the span of the $k_s$, $s\in S$. Let $A_S=(k(s-s'))$ and let $\lambda(S)$ be its smallest eigenvalue, with $\lambda(\emptyset)=\infty$. Upper indices as in $W^{R,b}_S$ name the space. A set is \emph{iid} if its points are independent and uniform. An iid set of at most $p_R(b)$ points almost surely has nonsingular $A_S$, since distinct characters are linearly independent and a nonzero trigonometric polynomial vanishes on a null set only. This proves the first part of Proposition~\ref{prop:mean}. We use:
\begin{itemize}
\item[(F1)] $W_S$ and $\lambda(S)$ do not increase when $S$ grows.
\item[(F2)] The mean of $W_S$ over $\TT_R$ is $1-\operatorname{rank}A_S/p_R(b)$. Deleting $m$ points from $S$ raises it by at most $m/p_R(b)$.
\item[(F3)] $(A_S^{-1})_{ss}=1/W_{S\setminus\{s\}}(s)$ if $A_S$ is nonsingular.
\item[(F4)] For $K>0$, $\lambda(S)\ge1/K$ if and only if every $a\in\mathbb C^S$ equals $f|_S$ for some $f$ with $\|f\|^2\le K|a|^2$.
\end{itemize}
For (F2) note that $W_S=\sum_i|\varphi_i|^2$ for an orthonormal basis $(\varphi_i)$ of the functions vanishing on $S$, and that each $|\varphi_i|^2$ has mean $1/p_R(b)$. (F3) is the Schur complement formula and (F4) minimal norm interpolation. Let $n\le p$ and $S_n=\{u_1,\dots,u_n\}$. Almost surely the nodes are distinct and $A_{S_n}=\Phi\Phi^*/p$ is nonsingular. Then
\begin{equation}\label{eq:V}
 V=\frac1p\sum_{j=1}^nX_j,\qquad X_j=\frac1{W^{R,1}_{S_n\setminus\{u_j\}}(u_j)} .
\end{equation}

\begin{lemma}\label{lem:log}
Let $S$ be iid with $m<p_R(b)=:P$ points and $y$ uniform and independent. Then $\EE\log(1/W_S(y))\le\frac P{P-m}\log P$.
\end{lemma}
\begin{proof}
Let $s_1,\dots,s_P$ be iid and $S_j=\{s_1,\dots,s_j\}$. Then $\log\det A_{S_P}=\sum_j\log W_{S_{j-1}}(s_j)$ and $\det A_{S_P}=P^{-P}|\det\Psi|^2$ with $\Psi=(e^{2\pi iw\cdot s_j})$. The determinant is a trigonometric polynomial in all coordinates with coefficients $\pm1$. Choose an integer vector $\eta$ for which the numbers $\eta\cdot w$ are distinct, and move $s_j$ in the direction $j\eta$ for all $j$ at once. Exactly one exponent, the one that sorts the $\eta\cdot w$ increasingly, then grows fastest. So on each such line $|\det\Psi|$ is the modulus of a polynomial on the unit circle with leading coefficient of modulus one, and $\EE\log|\det\Psi|\ge0$ by Jensen's formula. Hence $\sum_j\EE\log W_{S_{j-1}}(s_j)\ge-P\log P$. The terms are at most zero and do not increase in $j$. Keep those with $j>m$.
\end{proof}

\begin{lemma}\label{lem:sub}
Let $1\le r\le R$, let $Q\subset\TT_R$ be a cube of side $r$, $T$ finite and $w=\sup_QW_T>0$. For $0<\tau<1$ the set $\{y\in Q:W_T(y)<\tau w\}$ has volume at most $C|Q|\tau^{c/(r+\log(1/w))}$.
\end{lemma}
\begin{proof}
Let $g$ be holomorphic near $|z|\le4a$ with $|g(0)|=1$ and $|g|\le M_0$, $M_0\ge2$. By Jensen's formula it has at most $K=\log M_0/\log2$ zeros $z_i$ in $|z|<2a$. Divide them out by the Blaschke factors $b_i(z)=2a(z-z_i)/(4a^2-\bar z_iz)$ of the disc $|z|<2a$. The quotient $h$ has no zeros there, $|h|\le M_0$ and $|h(0)|\ge1$. Harnack's inequality for $\log(M_0/|h|)\ge0$ gives $|h|\ge M_0^{-2}$ on $[0,a]$, and $|b_i(x)|\ge|x-z_i|/(3a)$ there. Hence $|g(x)|\ge M_0^{-2}\prod_i\bigl(|x-z_i|/(3a)\bigr)$ on $[0,a]$, where an empty product is one. By H\"older's inequality the mean of $\prod_i(|x-z_i|/3a)^{-1/(2K)}$ is bounded, so $|\{x\in[0,a]:|g(x)|<\lambda M_0^{-2}\}|\le5a\lambda^{1/(2K)}$ for $0<\lambda<1$ by Markov's inequality.

Take $y_0\in\overline Q$ with $W_T(y_0)=w$ and an extremal $f$ there, $|f(y_0)|^2=w$. Then $W_T\ge|f|^2$. Apply the bound to $g(z)=f(y_0+z\omega)/f(y_0)$ for unit vectors $\omega$ with $a=\sqrt dr$. Here $M_0=2e^{8\pi r_1a}w^{-1/2}$, so $\log M_0\le C(r+\log(1/w))$. Take $\lambda=\tau^{1/2}M_0^2$. If $\lambda\ge1$, the bound is trivial. Otherwise $\lambda^{1/(2K)}\le2\tau^{1/(4K)}$. Integrate in polar coordinates about $y_0$.
\end{proof}

\begin{lemma}\label{lem:put}
Let $b-\varepsilon\ge1/4$, $0<\varepsilon\le1/8$, $J\subset S$ and $|J|\le M$ with $1\le M\le c\varepsilon R$. For $y\notin S$
\[
 W^{R,b}_S(y)\ge\Bigl(\frac{c\varepsilon}M\Bigr)^{2M}\prod_{j\in J}\min(1,|y-j|)^2\;W^{R,b-\varepsilon}_{S\setminus J}(y).
\]
\end{lemma}
\begin{proof}
For $j\in J$ take $h_j(u)=e^{2\pi iv_j\cdot(u-j)}-1$ with $v_j\in R^{-1}\ZZ^d$ along the largest coordinate $z$ of $y-j$. As $\varepsilon r_0R/M\ge1$, one can choose $|v_j|\le\varepsilon r_0/M$ with $|v_jz|\le1/2$ and $|v_jz|\ge\frac14\min(1,\varepsilon r_0|z|/M)$. Then $|h_j(y)|=2|\sin\pi v_jz|\ge(c\varepsilon/M)\min(1,|y-j|)$. Multiply an extremal function in the band $b-\varepsilon$ by all $h_j$. The frequencies stay in $b\Om$ by convexity, and the norm grows at most by the factor $C2^M$.
\end{proof}

\paragraph{Dead cubes.}
For large $R$ divide $\TT_R$ into $N^d$ cubes of side $r=R/N$ with $N=\lceil(\log R)^2\rceil$. Such a cube $Q$ is \emph{dead} for $T$ if $\sup_QW_T<e^{-r}$. Let $\dead^b(T)$ be the event that there is a dead cube for $T$ in the band $b$. It grows with $T$.

\begin{proposition}\label{prop:chain}
Let $S\cup\{y\}$ be iid with at most $p_R(1)$ points, $\zeta,\kappa,B>0$ and $M=\lfloor\kappa R/\log R\rfloor$. For large $R$, outside $\dead^b(S\cup\{y\})$ and an event of probability at most $e^{-BR}$ there is $J\subset S$ with $|J|\le M$ and $W^{R,b}_{S\setminus J}(y)>e^{-\zeta R}$. If moreover $0<q<d/2$ and $\varepsilon$ is as in Lemma~\ref{lem:put}, then for $0<s<1$
\[
\begin{aligned}
 &\PP\bigl(W^{R,b}_S(y)<s\text{ and not }\dead^{b-\varepsilon}(S\cup\{y\})\bigr)\\
 &\qquad\le C_q\bigl(se^{(\zeta+3\kappa)R}\bigr)^q+e^{-BR}.
\end{aligned}
\]
\end{proposition}
\begin{proof}
Let $m=|S|$ and suppose that no $J$ works. Given distinct $j_1,\dots,j_{i-1}$ in $S$ with $i\le M$, put $S_{i-1}=S\setminus\{j_1,\dots,j_{i-1}\}$. As $W_{S_{i-1}}(y)\le e^{-\zeta R}<1/4$, some combination $\sum_sc_sk_s$ over $S_{i-1}$ is at squared distance at most $e^{-\zeta R}$ from $k_y$, and $\sum|c_s|\ge1/2$. Some $j_i$ has $|c_{j_i}|\ge1/(2m)$, and solving for $k_{j_i}$ gives
\[
 W_{T_i}(j_i)\le4m^2e^{-\zeta R},\quad T_i=(S\cup\{y\})\setminus\{j_1,\dots,j_i\}.
\]
If $S\cup\{y\}$ has no dead cube, neither has $T_i$. By Lemma~\ref{lem:sub} the set $Z(T)$ where $W_{T}\le4m^2e^{-\zeta R}$ then has relative volume at most $Ce^{-c\zeta(\log R)^2}$ for $T=T_i$. Put $Z(T)=\emptyset$ if $T$ has a dead cube. Fix the indices of $j_1,\dots,j_M$, at most $m^M$ choices. Reveal first $T_M$, then $j_M$, then $j_{M-1}$ and so on. Each $j_i$ is uniform and independent of $T_i$ and lies in $Z(T_i)$. So the probability is at most $(Cme^{-c\zeta(\log R)^2})^M\le e^{-BR}$.

For the second claim use such a $J$ in the band $b-\varepsilon$. If $W^{R,b}_S(y)<s$, Lemma~\ref{lem:put} gives
\[
 \prod_{j\in S}\min(1,|y-j|)^2\le se^{\zeta R}(CM/\varepsilon)^{2M}\le se^{(\zeta+3\kappa)R}.
\]
The mean of the $-q$th power of the left side is at most $(1+R^{-d}\int_{|z|<1}|z|^{-2q}dz)^m\le C_q$. Use Markov's inequality.
\end{proof}

\section{From small boxes to large ones}\label{sec:local}
\paragraph{Localiser.}
Let $0<\delta\le1$ and let $\varrho$ be large, depending on $\delta$. Put $\eta=2\delta r_0/\sqrt d$, $N=\lfloor\pi\eta\varrho/e\rfloor$ and $g(u)=\prod_i\operatorname{sinc}(\eta u_i/N)^N$ with $\operatorname{sinc}x=\sin(\pi x)/(\pi x)$ and $\operatorname{sinc}0=1$. Then $N>d+2$. The spectrum of $g$ lies in $\delta\Om$, $|g|\le g(0)=1$, $\nabla g(0)=0$ and
\begin{equation}\label{eq:loc}
 |g(u)|+|\nabla g(u)|\le Ce^{-N}(\varrho/|u|_\infty)^N\quad(|u|_\infty\ge\varrho),
\end{equation}
where $N\ge c\delta\varrho$. If $f$ is bounded with spectrum in $b_1\Om$ and $b_2=b_1+\delta$, then $\varphi=f\,g(\cdot-y)$ is integrable with continuous Fourier transform supported in $b_2\Om$. By \eqref{eq:loc} its periodization $\operatorname{Per}\varphi(u)=\sum_{k\in\ZZ^d}\varphi(u+Rk)$ converges with its gradient, uniformly on bounded sets. Its Fourier coefficients are $R^{-d}\widehat\varphi(w)$, $w\in R^{-1}\ZZ^d$, so $\operatorname{Per}\varphi\in H_{R,b_2}$. Let $Q(a,\ell)$ be the cube of side $\ell$ about $a$. For $\ell\le R$ we identify it with $\TT_\ell$, so that $W^{\ell,b}_{S\cap Q(a,\ell)}$ makes sense.

\begin{lemma}\label{lem:patch}
Let $1/4\le b_1<b_2\le1$, $\delta=b_2-b_1$, $0<\xi\le c\delta$ and let $\ell\le R$ be large. Suppose that every $s\in S$ lies in a cube $Q_s$ of side $\ell$ that contains all points at maximum distance below $\ell/4$ from $s$, and that some $f_s\in H_{\ell,b_1}$ has $f_s(s)=1$, $f_s=0$ on the other points of $S\cap Q_s$ and $\sup|f_s|\le e^{\xi\ell/2}$. Then $\lambda^{R,b_2}(S)\ge e^{-2\xi\ell}$, and every cube of side $\ell$ has at most $C\ell^d$ points of $S$.
\end{lemma}
\begin{proof}
For the points $s$ in a cube of side $\ell/8$ the functions $f_s$ are linearly independent in $H_{\ell,b_1}$. This gives the last claim. Take the localiser with $\varrho=\ell/4$ and $F_s=\operatorname{Per}(f_sg(\cdot-s))$. Lifts of points of $S$ outside $Q_s$ have maximum distance at least $\varrho$ from $s$. So $F_s(s')-\delta_{ss'}$ is a sum of values of $f_sg(\cdot-s)$ at lifts of $s'$ at distance at least $\varrho$ from $s$. By \eqref{eq:loc}, the count of points and summation over dyadic shells all row and column sums of $E=(F_s(s')-\delta_{ss'})$ are at most $C\ell^de^{\xi\ell/2-N}\le1/2$. By Schur's test $\|E\|\le1/2$, so each $a\in\mathbb C^S$ equals $f|_S$ for $f=\sum b_sF_s$ with $|b|\le2|a|$. Also $\sup_u\sum_s|F_s(u)|$ and $\sup_s\int|F_s|$ are at most $C\ell^de^{\xi\ell/2}$, and Schur's test gives $\|f\|^2\le e^{2\xi\ell}|a|^2$. Use (F4).
\end{proof}
If $\lambda^{\ell,b_1}(S\cap Q)\ge e^{-\xi\ell}$ for a cube $Q$ of side $\ell$, functions $f_s$ exist for all $s\in S\cap Q$ by (F4).

\begin{lemma}\label{lem:transfer}
Let $b_1,b_2,\delta$ be as above, $0<\beta\le1/2$, $0<\xi\le c\delta\beta$ and $\ell\le R$ large. Let $S'$ have at most $C\ell^d$ points in each cube of side $\ell$ and $\lambda^{R,b_2}(S')\ge e^{-2\xi\ell}$. Let $f$ have spectrum in $b_1\Om$, $|f|\le1$, $|\nabla f|\le C$ and $f=0$ at all lifts $u$ of points of $S'$ with $|u-y|_\infty<\beta\ell$. Then some $F\in H_{R,b_2}$ vanishes on $S'$, agrees with $f$ at $y$ up to $e^{-4\xi\ell}$ in value and gradient, and has
\[
 \|F\|\le\Bigl(\frac{p_R(b_2)}{R^d}\int_{\RR^d}|f\,g(\cdot-y)|^2\Bigr)^{1/2}+e^{-4\xi\ell},
\]
where $g$ is the localiser with $\varrho=\beta\ell$. Consequently
\begin{align}
 W^{R,b_2}_{S'}(y)^{1/2}&\ge\bigl(1-C\delta-\tfrac C\ell\bigr)W^{\ell,b_1}_{S'\cap Q(y,\ell)}(y)^{1/2}-2e^{-4\xi\ell},\label{eq:T1}\\
 W^{R,b_2}_{S'}(y)&\ge c\,W^{\ell,b_1}_{S'\cap Q(a,\ell)}(y)-e^{-4\xi\ell},\label{eq:T2}
\end{align}
the first for $\xi\le c\delta/2$, the second for $y\in Q(a,(1-2\beta)\ell)$.
\end{lemma}
\begin{proof}
Let $F_0=\operatorname{Per}(f\,g(\cdot-y))$. By \eqref{eq:loc} its values on $S'$ have square sum at most $(Ce^{-N}(\ell/\beta)^C)^2$. Subtract the interpolant $h$ of these values from (F4), whose norm is at most $e^{\xi\ell}Ce^{-N}(\ell/\beta)^C$. On $Q(y,R)$ the other terms of the periodization add at most $Ce^{-N}(2\varrho/R)^N$ to $f\,g(\cdot-y)$. As $2\varrho\le R$, the $L^2$ norm of this sum is at most $Ce^{-N}\varrho^{d/2}$, uniformly in $R$. At $y$ its gradient is at most $Ce^{-N}$. If $\xi\le c\delta\beta$, then $N\ge6\xi\ell$, and with $h$ all errors are below $e^{-4\xi\ell}$ for large $\ell$. For \eqref{eq:T1} and \eqref{eq:T2} let $f\in H_{\ell,b_1}$ be extremal for the right side. Then
\[
 \int_{\RR^d}|f\,g(\cdot-y)|^2\le\int_{\TT_\ell}|f|^2\,\sup_u\sum_k|g(u+\ell k-y)|^2 .
\]
The supremum is at most $C$, and at most $1+Ce^{-2N}$ if $\beta=1/2$. As $p_R(b_2)\ell^d/(R^dp_\ell(b_1))\le(b_2/b_1)^d(1+C/\ell)$, this bounds $\|F\|$ by $C$, or by $1+C\delta+C/\ell$ if $\beta=1/2$. Finally $|F(y)|\le\|F\|W_{S'}(y)^{1/2}$.
\end{proof}

\begin{lemma}\label{lem:first}
Let $\gamma_1>1$, $\xi>0$, $b\in[1/2,1]$ and let $S$ be iid with at most $p_R(b)/\gamma_1$ points. For large $R$ we have $\PP(\lambda^{R,b}(S)<e^{-\xi R})\le R^{-1/2}$.
\end{lemma}
\begin{proof}
Choose a small $\varepsilon$ such that $|S|\le p_R(b-\varepsilon)/\gamma_1'$ for some $\gamma_1'>1$. By Lemma~\ref{lem:log} the mean of $R^{-d}\int\log(1/W^{R,b-\varepsilon}_S)$ is at most $C\log R$. A dead cube contributes at least $rN^{-d}$, so $\PP(\dead^{b-\varepsilon}(S))\le CN^{d+1}\log R/R$. If $\lambda(S)<e^{-\xi R}$, some $s\in S$ has $W_{S\setminus\{s\}}(s)<|S|e^{-\xi R}$ by (F3). Apply Proposition~\ref{prop:chain} to each $s$ with $q=1/4$, $\zeta=\kappa=\xi/16$ and $B=1$. The event $\dead^{b-\varepsilon}(S)$ is the same for all $s$ and is counted once. The rest has probability at most $|S|\bigl(C(|S|e^{-3\xi R/4})^{1/4}+e^{-R}\bigr)$.
\end{proof}

\section{Dimension two and above: tails}\label{sec:tails}
From here to Section~\ref{sec:planar} we have $d\ge2$. Put $\gamma_*=(1+\gamma)/2$, so that $n\le p/\gamma_*$ for large $R$.

\begin{proposition}\label{prop:dead}
Let $b\in[5/8,1]$ and let $S$ be iid with at most $p_R(b)/\gamma_*$ points. For large $R$ we have $\PP(\dead^b(S))\le\exp(-R^{6/5})$.
\end{proposition}
\begin{proof}
Fix a small $\delta$, $b_1=b-\delta$, and $\gamma_1>1$ with $\gamma_1<\gamma_*(b_1/b)^d$. Let $\ell=R/\lceil R^{3/4}\rceil$, let $\xi$ be a small constant and $K_0=\lceil c_5(r/\ell)^d\rceil$ with a small constant $c_5$. Replace $S$ by a Poisson process with the same mean number of points. This costs a factor $CR^{d/2}$ in probabilities. Consider the cubes $Q(a,\ell)$ with $a\in(\ell/4)\ZZ^d$. Call one \emph{bad} if it has more than $p_\ell(b_1)/\gamma_1$ points or $\lambda^{\ell,b_1}<e^{-\xi\ell}$ for its points. By a Chernoff bound and Lemma~\ref{lem:first} this has probability at most $2\ell^{-1/2}$.

The cubes split into $4^d$ classes of disjoint, hence independent, cubes. At least $K_0$ bad cubes occur with probability at most
\[
 4^d\bigl(C(\log R)^{2d}R^{-1/8}\bigr)^{K_0/4^d}\le\exp(-R^{13/10}),
\]
because $K_0\ge cR^{3d/4}(\log R)^{-2d}$ and $3d/4\ge3/2$. Here $d\ge2$ enters. A union of $K_0$ cubes has mean number of points at most $Cc_5r^d$. There are at most $e^{CK_0\log R}$ such unions and $K_0\log R$ is much smaller than $r^d$. So, except with probability $e^{-cr^d}$, every union of $K_0$ cubes has at most $Cc_5r^d$ points. Outside both events there are fewer than $K_0$ bad cubes, and the set $J$ of the points in bad cubes has $|J|\le Cc_5r^d$. As $r^d\ge R^{13/10}$, the two probabilities and the factor $CR^{d/2}$ together give at most $\exp(-R^{6/5})$.

Outside both events let $S'=S\setminus J$. Each $s\in S'$ lies in some $Q(a,\ell/4)$, and $Q(a,\ell)$ is not bad. So Lemma~\ref{lem:patch} gives $\lambda^{R,b}(S')\ge e^{-2\xi\ell}$. A cube $Q$ of side $r$ contains at least $\frac12(r/\ell)^d$ disjoint cubes $Q(a,\ell)$. In each the mean of $W^{\ell,b_1}_{S'\cap Q(a,\ell)}$ is at least $1-1/\gamma_1$ by (F2). As $W\le1$, \eqref{eq:T2} with a small $\beta$ gives $\int_QW^{R,b}_{S'}\ge c'r^d$ with $c'$ independent of $c_5$. By (F2) the points of $J$ lower this integral by at most $CR^d|J|/p\le Cc_5r^d$. For small $c_5$ we get $\sup_QW^{R,b}_S\ge c'/2>e^{-r}$.
\end{proof}

\begin{corollary}\label{cor:tail}
Let $b\in[3/4,1]$, $0<q<d/2$, $\zeta,\kappa,B>0$ and let $\varepsilon>0$ be small. Let $S\cup\{y\}$ be iid with at most $p_R(b)/\gamma_*$ points. For large $R$, with probability at least $1-e^{-BR}$ some $J\subset S$ with $|J|\le\kappa R/\log R$ has $W^{R,b-\varepsilon}_{S\setminus J}(y)\ge e^{-\zeta R}$, and $\PP(W^{R,b}_S(y)<s)\le C(se^{(\zeta+3\kappa)R})^q+e^{-BR}$ for $0<s<1$.
\end{corollary}

\begin{proof}
The set $S\cup\{y\}$ satisfies the hypothesis of Proposition~\ref{prop:dead} in the band $b-\varepsilon\ge5/8$ with a slightly smaller constant in place of $\gamma_*$. Use the first claim of Proposition~\ref{prop:chain} in the band $b-\varepsilon$ and the second in the band $b$, both with $B+1$ in place of $B$.
\end{proof}

\begin{proposition}\label{prop:reduce}
Let $\varepsilon>0$ be small, $\xi=c\varepsilon$, let $\ell$ be large with $R/\ell\in\ZZ$, and let $S\cup\{y\}$ be iid with at most $p/\gamma_*$ points. There is $S'\subset S$, a function of $S$, with $\lambda^{R,1}(S')\ge e^{-2\xi\ell}$, at most $C\ell^d$ points in each cube of side $\ell$ and $\EE|S\setminus S'|\le R^de^{-\xi\ell/9}$. With probability at least $1-e^{-\xi\ell/20}$
\begin{equation}\label{eq:reduce}
 W^{R,1}_S(y)\ge(1-C\varepsilon)W^{\ell,1-\varepsilon}_{S\cap Q(y,\ell)}(y)-e^{-\xi\ell/20}.
\end{equation}
\end{proposition}
\begin{proof}
Define bad cubes as before with $b_1=1-\varepsilon$. By (F3) and Corollary~\ref{cor:tail} on $\TT_\ell$ with $q=1/2$ and $\zeta=\kappa=\xi/16$, a cube is bad with probability at most $e^{-\xi\ell/4}$. Let $S'$ be $S$ without the points in bad cubes. Lemma~\ref{lem:patch} applies to $S'$. There are $(4R/\ell)^d$ cubes, and the number of points in one has second moment at most $C\ell^{2d}$. So Cauchy--Schwarz gives $\EE|S\setminus S'|\le CR^de^{-\xi\ell/8}$. By \eqref{eq:T1} and (F1) $W_{S'}(y)$ satisfies \eqref{eq:reduce} with an error of order $e^{-4\xi\ell}$. By (F2) $\EE[W_{S'}(y)-W_S(y)]\le Ce^{-\xi\ell/9}$. Use Markov's inequality.
\end{proof}

\begin{proposition}\label{prop:tail}
Let $0<q<\min(d/2,2)$ and let $S\cup\{y\}$ be iid with at most $p/\gamma_*$ points. Then $\PP(W^{R,1}_S(y)<1/t)\le Ct^{-q}$ for $C\le t\le e^{cR}$.
\end{proposition}
\begin{proof}
Fix a small $\varepsilon$ and take $\ell$ between $H\log t$ and $2H\log t$ with $R/\ell\in\ZZ$ and $H=40/\xi$, so that $e^{-\xi\ell/20}\le t^{-2}$. By \eqref{eq:reduce} it suffices to bound $\PP(W^{\ell,1-\varepsilon}_{S\cap Q(y,\ell)}(y)<4/t)$ up to $t^{-2}$. Given their number, the points in $Q(y,\ell)$ and $y$ are iid in $\TT_\ell$, and up to probability $t^{-2}$ there are few enough of them. Here translation makes $y$ uniform. Use Corollary~\ref{cor:tail} on $\TT_\ell$ with an exponent $q_1\in(q,\min(d/2,2))$ and with $\zeta,\kappa$ so small that $e^{(\zeta+3\kappa)\ell}$ is a small power of $t$.
\end{proof}

\section{Dimension three and above: the limit}\label{sec:three}
Let $\Lambda=\Lambda_\gamma$ and let $w^{(r)}=w(\Lambda\cap B(0,r))$. The closed subspaces of functions vanishing on $\Lambda\cap B(0,r)$ decrease to the subspace of those vanishing on $\Lambda$, so the orthogonal projections converge strongly. Hence $w^{(r)}\downarrow w(\Lambda)$ as $r\to\infty$. Let $S=\{u_1,\dots,u_{n-1}\}$, $y=u_n$ and $W^{(r)}(y)=W^{R,1}_{S\cap B(y,r)}(y)\ge W^{R,1}_S(y)$. For $j\le n$ let $W^{(r)}_j$ be the same quantity at the node $u_j$, that is $W^{R,1}_{U}(u_j)$ for the set $U$ of the other nodes in $B(u_j,r)$. For fixed $r$ the law of $W^{(r)}(y)$ tends to that of $w^{(r)}$. Indeed the points of $S-y$ in $B(0,r)$ converge in total variation to $\Lambda\cap B(0,r)$, the kernels converge locally uniformly with all derivatives to $\vol^{-1}\int_\Om e^{2\pi iw\cdot x}dw$, and the limit kernel matrix at distinct points is nonsingular.

\begin{lemma}\label{lem:mean}
For $d\ge2$ and $\gamma>1$ we have $\EE\,w(\Lambda_\gamma)=1-1/\gamma$. Hence $\EE[W^{(r)}(y)-W^{R,1}_S(y)]$ tends to zero as $R\to\infty$ and then $r\to\infty$.
\end{lemma}
\begin{proof}
By (F2) $\EE W_S(y)=1-(n-1)/p\to1-1/\gamma$. So $\EE w^{(r)}\ge1-1/\gamma$, and $r\to\infty$ gives one inequality. For the other let $\gamma'>1$, let $\varepsilon>0$ be small and consider the finite systems of ratio $\gamma=\gamma'(1-\varepsilon)^{-d}$. Let $L$ be large. Take $\ell\in[L,2L]$ with $R/\ell\in\ZZ$ and $S'$ from Proposition~\ref{prop:reduce}. In Lemma~\ref{lem:transfer} with $b_1=1-\varepsilon$, $b_2=1$ and $\beta=1/2$ let $f$ maximize $|f(y)|^2$ among the functions with $\|f\|\le1$ in the space $H$ of the body $(1-\varepsilon)\Om$ that vanish at the points $u\in S$ with $|u-y|_\infty<\ell/2$. Here $\|F\|\le1+C\varepsilon+C/R+e^{-4\xi\ell}$ with $C$ independent of $\varepsilon$. So $\EE W_{S'}(y)\ge(1-C\varepsilon)\EE|f(y)|^2-Ce^{-4\xi\ell}$, and by (F2) the return from $S'$ to $S$ costs at most $Ce^{-\xi\ell/9}$ in the mean. Moreover $|f(y)|^2$ is at least the extremal value for the points of $S$ in the fixed ball $B(y,2\sqrt d\,L)$. As $R\to\infty$ and then $L\to\infty$ we get $1-1/\gamma\ge(1-C\varepsilon)\EE w^*$, where $w^*$ belongs to the body $(1-\varepsilon)\Om$ and the intensity $\vol/\gamma$. By scaling $w^*$ has the law of $w(\Lambda_{\gamma'})$. Let $\varepsilon\to0$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:three}]
Let $d\ge3$ and fix $q\in(1,\min(d/2,2))$. All $X_j$ in \eqref{eq:V} have the law of $1/W_S(y)$. By Proposition~\ref{prop:tail}
\begin{align*}
 \PP(\max_jX_j>n^2)&\le Cn^{1-2q}\to0,\\
 \EE(\min(X_j,n^2)-T)_+&\le CT^{1-q}
\end{align*}
for fixed large $T$. So it suffices to treat $\min(X_j,T)$. The function $\varphi_T(w)=\min(1/w,T)$ is Lipschitz with constant $T^2$. By Lemma~\ref{lem:mean} we may replace $W_S$ by $W^{(r)}$ with a mean error that is small for large $R$ and $r$. For fixed $r$ the mean of $\varphi_T(W^{(r)}_j)$ tends to $\EE\varphi_T(w^{(r)})$. Two different nodes are at distance above $2r$ with probability tending to one, and then the points in the balls of radius $r$ around them are asymptotically two independent Poisson processes. So the variance of the average over $j$ tends to zero. Hence $\frac1n\sum_j\min(X_j,T)\to\EE\varphi_T(w(\Lambda))$ in probability for every $T$. The limits are bounded in $T$ by the tail bound, so $\EE[1/w(\Lambda)]<\infty$. Let $T\to\infty$ and use $p/n\to\gamma$.

If $\gamma<\gamma'$, keeping each point of $\Lambda_\gamma$ with probability $\gamma/\gamma'$ gives a version of $\Lambda_{\gamma'}\subset\Lambda_\gamma$. Hence $\gamma'v(\gamma')\le\gamma v(\gamma)$, and $v$ decreases strictly. By Jensen's inequality $v(\gamma)\ge\gamma^{-1}/\EE w(\Lambda_\gamma)=1/(\gamma-1)$. As $\EE[1-w(\Lambda_\gamma)]=1/\gamma\to0$ and $1/w(\Lambda_\gamma)\le1/w(\Lambda_2)$ in the coupling for $\gamma\ge2$, dominated convergence gives $\gamma v(\gamma)\to1$.
\end{proof}

\section{Pairs of points in the plane}\label{sec:planar}
Let $d=2$. For finite $T\subset\TT_R$ and $y\notin T$ let $q_{T,y}(u)$ be the supremum of $|u\cdot\nabla f(y)|^2$ over the $f\in H_{R,b}$ with $\|f\|\le1$ that vanish on $T\cup\{y\}$. The vector representing $f\mapsto u\cdot\nabla f(y)$ is a real function that depends linearly on $u$. Its projection onto the functions vanishing on $T\cup\{y\}$ is again real, and $q_{T,y}(u)$ is the squared norm of this projection. So $q_{T,y}$ is a real positive semidefinite quadratic form with $q_{T,y}(u)\le C|u|^2$. The same argument applies to $q_\Lambda$. This is the first claim of Theorem~\ref{thm:two}.

Lemma~\ref{lem:put} is too lossy here, because one factor can vanish at two nodes near $y$.

\begin{lemma}\label{lem:planar}
Let $b-\varepsilon\ge1/4$, $0<\varepsilon\le1/8$, $M\ge1$ and $\ell\ge CM/\varepsilon$. Let $T\subset\TT_\ell$ be finite, $y\notin T$, $J\subset T$ with $|J|\le M$, and let $f\in H_{\ell,b-\varepsilon}$ vanish on $T\setminus J$ with $\|f\|\le1$. Let $z_1,\dots,z_k$ be the vectors $x-y$ with $x\in J$ and $|x-y|<1$, ordered by length. Let $\phi_i$ be the angle between $z_i$ and $z_{i+1}$,
\[
 m_i=|z_i|\max(|\sin\phi_i|,|z_{i+1}|)\ (i<k),\quad m_k=|z_k| .
\]
With $\upsilon=(c\varepsilon/M)^{4M+8}$ and $|z_1|=1$ for $k=0$
\[
\begin{aligned}
 W^{\ell,b}_T(y)&\ge\upsilon|f(y)|^2\prod_{i\ \mathrm{odd}}m_i^2,\\
 (\det q^{\ell,b}_{T,y})^{1/2}&\ge\upsilon|f(y)|^2\,|z_1|\prod_{i\ \mathrm{even}}m_i^2 .
\end{aligned}
\]
\end{lemma}
\begin{proof}
We may take $r_0$ small. Let $s$ be the largest multiple of $1/\ell$ with $s\le\varepsilon r_0/(2(M+2))$, so that $s\ge c\varepsilon/M$, and put $\Psi_x(u)_i=(e^{2\pi is(u-x)_i}-1)/(2\pi is)$ for $i=1,2$. For $|u-x|\le2$ this is $u-x$ up to an error $Cs|u-x|^2$. For $0<|x-y|<1$ the factor $h_x(u)=s\,\overline{\Psi_x(y)}\cdot\Psi_x(u)/|\Psi_x(y)|$ vanishes at $x$, has modulus at most one and $|h_x(y)|\ge\frac s2|x-y|$. For two points $x=y+z$ and $x'=y+z'$ with $|z|\le|z'|<1$ and angle $\phi$ we claim that some $h$, which is $h_xh_{x'}$ or one factor of another form, vanishes at both, with $|h|\le1$ and $|h(y)|\ge cs^2|z|\max(|\sin\phi|,|z'|)$. If $|\sin\phi|<|z'|$ take $h_xh_{x'}$. Otherwise take the single factor
\[
 h(u)=s\,\frac{\Psi_x(u)\wedge\Psi_x(x')}{|\Psi_x(x')|},\qquad v\wedge v'=v_1v'_2-v_2v'_1 .
\]
Here $(y-x)\wedge(x'-x)=-z\wedge z'$ and $|x'-x|\le2|z'|$, so $|h(y)|\ge s|z|(\frac14|\sin\phi|-Cs|z'|)\ge\frac s8|z||\sin\phi|$. For every $j\in J$ with $|y-j|\ge1$ use $h_j/2$ with the function $h_j$ of Lemma~\ref{lem:put} for $2(M+2)$ in place of $M$. Its modulus is at most one, and at $y$ it is at least $c\varepsilon/M$. All these factors have frequencies in $\frac{\varepsilon}{2(M+2)}\Om$. We multiply $f$ by at most $M+1$ of them, so by convexity the products lie in the band $b$. Their norms are at most $C$, since $p_\ell(b)\le Cp_\ell(b-\varepsilon)$.

For the first claim multiply $f$ by the factors of the pairs $(z_1,z_2),(z_3,z_4),\dots$, of a last single point and of the distant points. For the second claim let first $k\ge1$ and leave $x_1=y+z_1$ aside. Let $G$ be the product of $f$, the factors of the pairs $(z_2,z_3),(z_4,z_5),\dots$, the factor of $z_k$ if $k$ is even, and those of the distant points. With $\nu=\Psi_y(x_1)/|\Psi_y(x_1)|$ and $\hat z=z_1/|z_1|$ the functions
\[
 s\,G\,(\Psi_y\wedge\nu),\qquad s\,G\,(\hat z\cdot\Psi_y)\,h_{x_1}
\]
vanish on $T\cup\{y\}$. Their derivatives at $y$ in direction $u$ are $sG(y)\,u\wedge\nu$ and $sG(y)(u\cdot\hat z)h_{x_1}(y)$. As the norms are at most $C$, $q^{\ell,b}_{T,y}(u)$ is at least $c$ times the sum of the squared moduli. Since $|\nu-\hat z|\le Cs$, this sum is at least a quadratic form in $u$ of determinant at least $cs^6|G(y)|^4|z_1|^2$. The determinant is monotone on positive semidefinite forms, so $(\det q^{\ell,b}_{T,y})^{1/2}\ge cs^3|G(y)|^2|z_1|$. Insert the lower bounds for the factors of $G$ at $y$. For $k=0$ let $G$ be the product of $f$ and the factors of the distant points, and for $u\ne0$ use $sG\,\hat u\cdot\Psi_y$ with $\hat u=u/|u|$.
\end{proof}

\begin{proposition}\label{prop:planar}
Let $\omega=1/16$ and let $S\cup\{y\}$ be iid with at most $p/\gamma_*$ points. For $C\le t\le e^{cR}$
\begin{align}
 \PP\bigl(W^{R,1}_S(y)<\tfrac1t,\ |x-y|\ge t^{\omega-\frac12}\ \forall x\in S\bigr)&\le Ct^{-1-\omega^2/2},\label{eq:far}\\
 \PP\bigl((\det q^{R,1}_{S,y})^{-1/2}>t\bigr)&\le Ct^{-17/16}.\label{eq:det}
\end{align}
\end{proposition}
\begin{proof}
\emph{Moments.} Let $\ell\ge2$ and let $T$ be a set of at most $C\ell^2$ iid points of $\TT_\ell$. With $p_1=1+\omega-\omega^2$ we claim
\[
 \EE\sum_J|z_1|^{2\omega}\prod_{i\ \mathrm{odd}}m_i^{-2p_1}\le C,\quad
 \EE\sum_J|z_1|^{-9/8}\prod_{i\ \mathrm{even}}m_i^{-9/4}\le C,
\]
where $J$ runs over the subsets of $T\cap B(y,1)$, nonempty in the first sum. Fix the indices of $k$ points of $T$. They all lie in $B(y,1)$ with probability $(\pi/\ell^2)^k$. Given this, the vectors from $y$ to them are $k$ independent uniform points of the unit disc, which $z_1,\dots,z_k$ lists by length. Given also their lengths, the angles $\phi_i$ of disjoint pairs $(z_i,z_{i+1})$ are independent and uniform. For $1\le s\le9/8$ and $0<x\le1$ the mean of $\max(|\sin\phi|,x)^{-2s}$ over a uniform angle is at most $Cx^{1-2s}$. So given the lengths the first product has mean at most $C^k\prod|z_i|^{-a_i}$ with $a_1=2p_1-2\omega$, $a_i=2p_1$ for odd $i\ge3$ and $a_i=2p_1-1$ for even $i$. As $|z_i|^{-1/2}\le|z_{i-1}|^{-1/2}$, we may move the exponent $1/2$ from each odd $i\ge3$ to $i-1$. Then all exponents are at most $2-2\omega^2<2$, and the mean is at most $C^k$. For the second product the exponents in this bound are $9/8$ for $i=1$, $9/4$ for even $i$ and $5/4$ for odd $i\ge3$. Moving $1/2$ from each even $i$ to $i-1$ makes them at most $7/4$. Summing over $J$ gives at most $\sum_k\binom{|T|}k(\pi/\ell^2)^kC^k\le C$.

\emph{Bound \eqref{eq:far}.} As in Proposition~\ref{prop:tail} pass to a box of side $\ell$ of order $\log t$, up to probability $Ct^{-2}$. Corollary~\ref{cor:tail} gives $J$ with $|J|\le\kappa\ell/\log\ell$ and $f$ in the band $1-2\varepsilon$ with $|f(y)|^2\ge e^{-\zeta\ell}$. Lemma~\ref{lem:planar} yields $\prod_{i\ \mathrm{odd}}m_i^{-2}\ge\frac14t^{1-\vartheta}$, where $\vartheta$ is as small as we like. All $|z_1|\ge t^{-1/2+\omega}=:a$. By Markov's inequality with the power $p_1$ and the factor $(|z_1|/a)^{2\omega}\ge1$ the probability is at most $Ct^{-p_1(1-\vartheta)+\omega(1-2\omega)}=Ct^{-1-\omega^2+p_1\vartheta}$.

\emph{Bound \eqref{eq:det}.} Take $\ell$ of order $\log t$ with $\eta_0=e^{-\xi\ell/40}\le t^{-10}$ and $S'$ from Proposition~\ref{prop:reduce}. Let $(\psi_i)$ be an orthonormal basis of the functions in $H_{R,1}$ that vanish on $S'$ and are orthogonal to those vanishing on $S$. By Bernstein's inequality the mean of $\sum_i(|\psi_i|^2+|\nabla\psi_i|^2)$ over $\TT_R$ is at most $C|S\setminus S'|/p$. So this sum is at most $\eta_0^2$ at $y$ except with probability $Ct^{-20}$. Also $W_S(y)\ge t^{-4}$ except with probability $Ct^{-3}$ by Proposition~\ref{prop:tail}. For a unit vector $u$ transfer the extremal function of $q^{\ell,1-\varepsilon}_{S\cap Q(y,\ell),y}(u)$ by Lemma~\ref{lem:transfer}, subtract its projections on the $\psi_i$, and cancel its value at $y$ by a multiple of the extremal function of $W_S(y)$. The result vanishes on $S\cup\{y\}$, has norm at most $3$ and loses at most $t^{-5}$ in the derivative. Hence $3q^{R,1}_{S,y}(u)^{1/2}\ge q'(u)^{1/2}-t^{-5}$ with the form $q'=q^{\ell,1-\varepsilon}_{S\cap Q(y,\ell),y}$ of the box. Suppose that $(\det q')^{1/2}\ge36/t$. As the eigenvalues of $q'$ are at most $C$, both are at least $ct^{-2}$. So $t^{-5}\le\frac12q'(u)^{1/2}$ for large $t$, hence $q^{R,1}_{S,y}\ge q'/36$ and $(\det q^{R,1}_{S,y})^{1/2}\ge1/t$. It therefore suffices to bound the probability that $(\det q')^{-1/2}>t/36$. As for \eqref{eq:far}, up to probability $Ct^{-2}$ the second bound of Lemma~\ref{lem:planar} gives $|z_1|^{-1}\prod_{i\ \mathrm{even}}m_i^{-2}\ge ct^{1-\vartheta}$ for some $J$, with $\vartheta$ as small as we like. Take $\vartheta$ with $\frac98(1-\vartheta)\ge\frac{17}{16}$. The second claim on moments bounds the mean of the $\frac98$th power of the left side, summed over $J$. Use Markov's inequality.
\end{proof}

\begin{lemma}\label{lem:law}
For a sequence of ratio $\gamma>1$ let $S\cup\{y\}$ be iid with $n-1$ points. Then $q^{R,1}_{S,y}$ converges in law to $q_{\Lambda_\gamma}$, $\EE(\det q_{\Lambda_\gamma})^{-1/2}<\infty$, and $\EE\min((\det q^{R,1}_{S,y})^{-1/2},h_R)\to\EE(\det q_{\Lambda_\gamma})^{-1/2}$ whenever $h_R\to\infty$ and $h_R\le n$.
\end{lemma}
\begin{proof}
For the points in a fixed ball $B(y,r)$ convergence in law follows as in Section~\ref{sec:three}, and $q_{\Lambda\cap B(0,r)}\downarrow q_\Lambda$. So it suffices that the trace of the difference between the forms for $S\cap B(y,r)$ and $S$ has small mean. This trace is $\sum_i|\nabla\psi_i(y)|^2$ for an orthonormal basis of the functions that vanish on $S\cap B(y,r)$ and $y$ and are orthogonal to those vanishing on $S\cup\{y\}$. Write $\psi_i$ as a convolution with a Schwartz function whose transform is one on $\Om$. Then
\[
 \sum_i|\nabla\psi_i(y)|^2\le C\int\sum_i|\psi_i(u)|^2\,(1+|u-y|)^{-5}\,du .
\]
The part $|u-y|>r/2$ contributes at most $C/r$. For the other $u$ the sum is at most $\Delta(u)=W_{S_+\cap B(u,r/2)}(u)-W_{S_+}(u)$ with $S_+=S\cup\{y\}$. The points of $S_+$ are exchangeable, so we may average over the choice of $y$ among them. With the sum $G(u)$ of the periodized weights $(1+|u-x|)^{-5}$ over $x\in S_+$ the mean of this part is at most $\frac{CR^2}n\EE[\Delta(u)G(u)]$ for uniform $u$. As $n/R^2$ is bounded, so is $\EE G(u)^2$. By Cauchy--Schwarz the mean is at most $C(\EE\Delta(u)^2)^{1/2}\le C(\EE\Delta(u))^{1/2}$, and Lemma~\ref{lem:mean} applies. The other claims follow from \eqref{eq:det}, which makes the truncated variables uniformly integrable.
\end{proof}

\section{Dimension two: the logarithm}\label{sec:two}
Let $\rho=\vol/\gamma$ and $K_*=\pi\rho\,\EE(\det q_{\Lambda_\gamma})^{-1/2}$. This is finite by Lemma~\ref{lem:law} and positive since $q_\Lambda$ is bounded. Let $S,y$ and $W^{(r)}$ be as in Section~\ref{sec:three}.

\begin{proposition}\label{prop:single}
Let $R\to\infty$ and $t\to\infty$ with $t\le n^2$. Then $\limsup t\,\PP(W^{R,1}_S(y)<1/t)\le K_*$, and the left side is bounded for all $C\le t\le n^2$. For $t\le n$ and fixed $r\ge2$ the lower limit of $t\,\PP(W^{(r)}(y)<1/t)$ is at least a number $K_r$ with $K_r\to K_*$ as $r\to\infty$.
\end{proposition}
\begin{proof}
By \eqref{eq:far} we may assume that some $x\in S$ has $|x-y|<a=t^{-1/2+\omega}$. There are $n-1$ choices for $x$. Given one, write $y=x+z$ with $z$ uniform in the disc of radius $a$ and independent of the rest $S''\cup\{x\}$. The extremal function for $q=q_{S'',x}$ in direction $z$ and Taylor's formula give $W_S(y)^{1/2}\ge q(z)^{1/2}-C|z|^2$. So $W_S(y)<1/t$ implies $q(z)<(1+o(1))/t$. The area of these $z$ is at most $\min(\pi a^2,(1+o(1))\pi t^{-1}(\det q)^{-1/2})$. The probability is thus at most
\[
 (1+o(1))\frac{n\pi}{R^2t}\,\EE\min\bigl((\det q)^{-1/2},t^{2\omega}\bigr).
\]
Use Lemma~\ref{lem:law} and $n/R^2\to\rho$.

For the lower bound fix $A\ge1$ and count the $x\in S$ with $|x-y|\le At^{-1/2}$ and $W^{(r)}(y)<1/t$. The mean number of pairs of such $x$ is at most $C_At^{-2}$, so $\PP(W^{(r)}(y)<1/t)$ is at least the mean count minus $C_At^{-2}$. Let $q'$ be the form at $x$ for the points of $S''$ in $B(x,r-1)$. Every $f$ of norm one that vanishes at $x$ and there has $|f(y)|\le q'(z)^{1/2}+C|z|^2$. With $z=t^{-1/2}x'$ the lower limit of $t$ times the mean count is at least $\rho\int_{|x'|\le A}\PP(q_{\Lambda\cap B(0,r-1)}(x')<1)\,dx'$. Let $A\to\infty$. This gives $K_r=\pi\rho\,\EE(\det q_{\Lambda\cap B(0,r-1)})^{-1/2}$, and $K_r\to K_*$ by monotone convergence.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:two}]
Let $0<\omega<1/4$ and $T=n^{1-\omega}$. For the lower bound put $Y_j=\min(1/W^{(r)}_j,T)\le X_j$. By Proposition~\ref{prop:single} $\EE Y_j\ge(K_r-o(1))(1-\omega)\log n$, $\EE Y_j\le C\log n$ and $\EE Y_j^2\le CT$. Pairs with $|u_i-u_j|\le2r$ contribute at most $CnT(\log n)^2$ to the second moment of $\sum Y_j$, as a node has more than $(\log n)^2$ neighbours with negligible probability. For $|u_i-u_j|>2r$ the numbers of nodes in the two balls among the $n-2$ others are multinomial. Their joint probabilities exceed the products of the probabilities of two binomial variables with $n-2$ trials by at most the factor $(1-\pi r^2/R^2)^{-m}$, where $m$ is the sum of the numbers. This is $1+O(n^{-1/2})$ for $m\le n^{1/2}$ and bounded always, and by Chernoff's bound $m>n^{1/2}$ has probability at most $n^{-3}$. As $Y_j$ does not decrease when a node is added, its mean for $n-2$ other nodes is at most $\EE Y_j$. So
\[
 \operatorname{Var}\Bigl(\sum_jY_j\Bigr)\le CnT(\log n)^2+C_rn^{3/2}(\log n)^2=o(n^2).
\]
So $\sum_jX_j\ge(K_r-o(1))(1-\omega)n\log n$ with probability tending to one.

For the upper bound let $Z=\sum_j\min(X_j,T)/(n\log n)$. Then $\limsup\EE Z\le K_*(1-\omega)$, and by the lower bound $Z\ge K_*(1-\omega)-\eta$ with probability tending to one for every $\eta>0$. Hence $Z\to K_*(1-\omega)$ in probability. Moreover $\PP(\max_jX_j>n^{1+\omega})\le Cn^{-\omega}$ and
\[
 \EE\sum_j\bigl(\min(X_j,n^{1+\omega})-T\bigr)_+\le n\int_T^{n^{1+\omega}}\frac Ct\,dt=2C\omega\,n\log n .
\]
As $\omega$ is arbitrary, $\sum_jX_j/(n\log n)\to K_*$ in probability. By \eqref{eq:V} $V/\log n\to K_*/\gamma=c(\gamma)$.

Without zeros the supremum of $|u\cdot\nabla g(0)|^2$ is $4\pi^2u^TMu$. So $q_\Lambda\le4\pi^2M$, which gives the lower bound for $c$. In the coupling by thinning $q_{\Lambda_\gamma}$ increases with $\gamma$. Hence $\gamma^2c(\gamma)$ does not increase and $c$ decreases strictly. Let $P_\gamma$ be the projection of $H$ onto the closed span of the kernels at the points of $\Lambda_\gamma$ in this coupling. For every kernel $\kappa_x$ stationarity and Lemma~\ref{lem:mean} give $\EE\|P_\gamma\kappa_x\|^2=1/\gamma$. So the decreasing projections $P_\gamma$ tend strongly to zero almost surely. As the derivative vectors at zero are orthogonal to $\kappa_0$, this yields $q_{\Lambda_\gamma}\to4\pi^2M$. For $\gamma\ge2$ the variables $(\det q_{\Lambda_\gamma})^{-1/2}$ are bounded by the integrable one at $\gamma=2$. Dominated convergence shows that the ratio tends to one.
\end{proof}

\section{Dimension one: the lower bound}\label{sec:lower}
Now $\Om=[-h,h]$ and $\vol=2h$. Let $I(\theta)$ be the integral in \eqref{eq:root}. It is continuous and strictly increasing on $[0,1)$ from $I(0)=\pi/2$ to infinity. So $\theta(\gamma)$ exists, is unique and increases continuously from $0$ to $1$. This gives the first properties of $\tau$. Expanding $1/\cosh u=2\sum_k(-1)^ke^{-(2k+1)u}$ we get $I'(0)=2G$, hence $\theta(\gamma)\sim\pi(\gamma-1)/(4G)$ as $\gamma\downarrow1$. From $2/(1-\theta)-1\le I(\theta)\le2/(1-\theta)$ we get $1-\theta(\gamma)\sim4/(\pi\gamma)$ as $\gamma\to\infty$. These are the two limits. Substituting $x=1/\cosh u$ gives
\begin{equation}\label{eq:arc}
 \int_0^1\bigl(e^{\theta\operatorname{arccosh}(1/x)}-1\bigr)dx=\theta I(\theta)\quad(0\le\theta<1),
\end{equation}
and $\int_0^1\operatorname{arccosh}(1/x)\,dx=\pi/2$.

\begin{lemma}\label{lem:slit}
Let $0<2H<R$ and $y\notin S$. With $\log0=-\infty$, here and below,
\[
 \tfrac12\log W^{R,1}_S(y)\le2\pi hH-\sum_{s\in S,\,|s-y|<H}\operatorname{arccosh}\frac H{|s-y|}.
\]
\end{lemma}
\begin{proof}
If $W^{R,1}_S(y)=0$, there is nothing to prove. Otherwise let $y=0$, $\|f\|\le1$, $f=0$ on $S$ and $f(0)\ne0$. The map $z=2H\omega/(1+\omega^2)$ takes the unit disc onto the plane $D$ slit along the real $x$ with $|x|\ge H$. The function $U=H\operatorname{Re}\frac{1-\omega^2}{1+\omega^2}$ is harmonic on $D$ with $U(0)=H$ and $U>|\operatorname{Im}z|$. For real $s$ with $0<|s|<H$ the Green function $g_s$ of $D$ with pole $s$ has $g_s(0)=\operatorname{arccosh}(H/|s|)$. Since $\log|f|\le2\pi h|\operatorname{Im}z|$, the function $\log|f|-2\pi hU+\sum_sg_s$ is subharmonic in $D$ and has boundary values at most zero. So it is at most zero at the origin. Take the supremum over these $f$.
\end{proof}

Let $\gamma_1>\gamma$, $\theta_1=\theta(\gamma_1)$ and $\rho_1=2h/\gamma_1$. For a Poisson process of intensity $\rho_1$ on $\RR$ and an integer $H\ge1$ let $L_H$ be the sum of $\operatorname{arccosh}(H/|t|)$ over its points with $|t|<H$, minus $2\pi hH$. By scaling $L_H$ is distributed as a sum of $H$ independent copies of $L_1$, and by \eqref{eq:arc}
\[
 \log\EE e^{\theta L_1}=2h\theta\Bigl(\frac{2I(\theta)}{\gamma_1}-\pi\Bigr)=:K(\theta).
\]
$K$ is strictly convex with zeros at $0$ and $\theta_1$. So $\alpha=K'(\theta_1)>0$, and Cram\'er's theorem gives $\PP(L_H\ge\alpha H)\ge e^{-(\theta_1+o(1))\alpha H}$.

Let $0<\eta<1$ and $H=\lceil(1-\eta)\log n/(\theta_1\alpha)\rceil$. A Poisson process of intensity $\rho_1$ on $\TT_R$ has at most $n$ points with probability tending to one, since $\rho_1<2h/\gamma$. So we may regard it as part of $S_n$. Take $\lfloor R/(3H)\rfloor$ disjoint intervals of length $3H$ in $\TT_R$. In each look for a point $y$ of the process in the central unit interval for which the sum in Lemma~\ref{lem:slit} over the other points $s\ne y$ of the process is at least $2\pi hH+\alpha H$. By the Mecke formula the mean number of such points is $\rho_1\PP(L_H\ge\alpha H)\ge n^{-(1-\eta)-o(1)}$, and the same bound holds for the probability of having one. Indeed the number of points in a unit interval is Poisson with fixed mean, so that values above $\log n$ contribute at most $n^{-3}$ to the mean. The $n^{1-o(1)}$ intervals are independent. So with probability tending to one some node has $X_j\ge e^{2\alpha H}\ge n^{2(1-\eta)/\theta_1}$ by Lemma~\ref{lem:slit}. More nodes only increase the sum. With $\eta\to0$ and $\gamma_1\to\gamma$ we get for every $\eta'>0$
\begin{equation}\label{eq:low}
 V\ge p^{-1}\max_jX_j\ge n^{\tau(\gamma)-\eta'}
\end{equation}
with probability tending to one.

\section{Dimension one: the upper bound}\label{sec:upper}
In this section $\TT=\RR/\ZZ$ and means are integrals over $\TT$. Let $k(v)=\log|2\sin\pi v|$, which has mean zero, and $k_\delta(v)=\log|2\sin\pi(v+i\delta)|$ for $\delta>0$. With the Poisson kernel $P_\delta(v)=\sum_me^{-2\pi|m|\delta}e^{2\pi imv}$
\begin{equation}\label{eq:kd}
 k\le k_\delta,\qquad k_\delta=P_\delta*k+\pi\delta .
\end{equation}
For a probability measure $\sigma$ on $\TT$ put $J_\sigma=k*P_\delta*\sigma-k$, $m_\sigma=-\min J_\sigma$ and $G_\sigma=J_\sigma+m_\sigma\ge0$. As $J_\sigma$ has mean zero, $m_\sigma$ is the mean of $G_\sigma$.

\begin{lemma}\label{lem:moment}
For $\delta>0$, $0<\theta<1$ and every $\sigma$ the mean of $e^{\theta G_\sigma}-1$ is at most $\frac2\pi I(\theta)(e^{\theta m_\sigma}-1)$.
\end{lemma}
\begin{proof}
With $x=\cot\pi v$ the mean becomes the Poisson integral at $i$ over the boundary of the upper half plane. From $k(v-\beta)-k(v)=\log|\sin\pi\beta|+\log|x-\cot\pi\beta|$ we see that $G_\sigma=\operatorname{Re}\Psi$ on the boundary for
\[
 \Psi(z)=\mathrm{const}+\int\log(z-x_\beta)\,d(P_\delta*\sigma)(\beta),\quad x_\beta=\cot\pi\beta .
\]
Here $0<\operatorname{Im}\Psi<\pi$, $\operatorname{Re}\Psi$ is the Poisson integral of $G_\sigma\ge0$ and grows at most like $\log|z|$, and $\operatorname{Re}\Psi(i)=m_\sigma$. Let $h_0$ be the bounded-growth harmonic function in the strip $\{t+i\varphi:0<\varphi<\pi\}$ with boundary values $\operatorname{sgn}(t)(e^{\theta|t|}-1)$ on both sides. It vanishes for $t=0$ by symmetry. The function $e^{\theta t}-1-h_0(t,\varphi)$ is subharmonic in the half strip $t>0$, zero on its boundary and $O(e^{\theta t})$ with $\theta<1$. By the Phragm\'en--Lindel\"of principle it is at most zero, so $e^{\theta t}-1\le h_0(t,\varphi)$ for $t\ge0$. The function $h_0\circ\Psi$ is harmonic in the half plane and $O(|z|^\theta)$. As $\theta<1$, it is the Poisson integral of its boundary values, and these are at least $e^{\theta G_\sigma}-1$. So the mean of $e^{\theta G_\sigma}-1$ is at most $h_0(m_\sigma,\varphi_0)$ with $\varphi_0=\operatorname{Im}\Psi(i)$.

It remains to bound the slope. The Poisson integral gives $h_0(t,\varphi)=\EE\,b_0(t+U)$ with the boundary function $b_0$ and $U$ of density $\frac1\pi q\cosh u/(\sinh^2u+q^2)$, $q=\sin\varphi$. Hence $\partial_th_0\le\theta e^{\theta t}\EE e^{\theta|U|}$ for $t\ge0$. Since $U$ has the law of $\operatorname{arcsinh}(q\tan B)$ with $B$ uniform on $(-\pi/2,\pi/2)$, the last mean does not decrease in $q$, and at $q=1$, where $U$ has density $1/(\pi\cosh u)$, it is $\frac2\pi I(\theta)$. Integrate from $0$ to $m_\sigma$.
\end{proof}

\begin{lemma}\label{lem:dual}
Let $0<\delta\le1/4$. There are a finite set $\mathcal N$ of probability measures on $\TT$ and a number $C_\delta$ such that the following holds for $0<\varepsilon\le1/8$, every $\ell$ with $M=2\lfloor(1-\varepsilon)h\ell\rfloor\ge2$ and every finite $T\subset\TT\setminus\{0\}$ with $|T|\le M$. Some $F\in H_{\ell,1-\varepsilon}$ vanishes on $\ell T$ and has $F(0)=1$ and
\[
 \log\sup|F|\le\max_{\sigma\in\mathcal N}D_\sigma(T)+C\delta M+C_\delta,
\]
where $D_\sigma(T)=\sum_{x\in T}G_\sigma(x)-Mm_\sigma$.
\end{lemma}
\begin{proof}
Let $K$ be an even integer between $\delta^{-2}$ and $\delta^{-2}+2$, and let $X$ be the set of the $j/K$ with $1\le j\le K-1$. For weights $\lambda\ge0$ on $X$ of sum $M-|T|$ let
\[
\begin{aligned}
 A(\lambda,\sigma)=\int\Bigl[&\sum_{x\in T}(k_\delta(v-x)-k(x))\\
 &+\sum_{x\in X}\lambda_x(k_\delta(v-x)-k(x))\Bigr]d\sigma(v).
\end{aligned}
\]
By the minimax theorem some $\lambda$ has $\max_\sigma A(\lambda,\sigma)=\max_\sigma\min_\lambda A$. By \eqref{eq:kd} the right side is the maximum over $\sigma$ of $\sum_{x\in T}J_\sigma(x)+(M-|T|)\min_XJ_\sigma+\pi\delta M$. The function $k*P_\delta*\sigma$ has Lipschitz constant $C/\delta$ and $-k$ decreases away from $0$, so $\min_XJ_\sigma\le-m_\sigma+C\delta$. Hence the value is at most $\sup_\sigma D_\sigma(T)+C\delta M$. The functions $k_\delta*\sigma$ are equicontinuous and bounded, so finitely many $\sigma$ suffice up to an error $C\delta M$.

Round the optimal $\lambda$ to integers with the same sum. This costs a number $C_\delta$. Let $Z$ be the multiset of $T$ and the points of $X$ with these multiplicities and $F(u)=\prod_{x\in Z}\bigl(\sin\pi(u/\ell-x)/\sin(-\pi x)\bigr)$. As $|Z|=M$ is even, $F$ has frequencies $j/\ell$ with $|j|\le M/2$. By \eqref{eq:kd} $\log|F(\ell v)|\le\sum_{x\in Z}(k_\delta(v-x)-k(x))$, which is at most the value plus $C_\delta$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:one}]
Let $0<\theta<\theta(\gamma)$ and $0<\eta<1$. We show $V\le n^{2/\theta-1+6\eta}$ with probability tending to one. Choose in this order
\begin{itemize}
\item $\varepsilon$ small and $\gamma_2\in(1,\gamma(1-\varepsilon))$ with $\frac2\pi I(\theta)<\gamma_2$, and $\xi=c\varepsilon$ as in Lemmas~\ref{lem:patch} and~\ref{lem:transfer} with $\delta=\varepsilon$, $\beta=1/2$,
\item $m_1>0$ with $\frac2\pi I(\theta)(e^{\theta m}-1)\le\gamma_2\theta m$ for $0\le m\le m_1$, and then $\kappa\in(0,\theta m_1]$ and $c_6>0$ with $\frac2\pi I(\kappa/m_1)(e^\kappa-1)\le\gamma_2(1-c_6)\kappa$, which is possible as $\frac2\pi I(0)=1<\gamma_2$,
\item a large $L$, and $\ell=L\log n$, $M=2\lfloor(1-\varepsilon)h\ell\rfloor$,
\item $\delta\in(0,1/4]$ with $C\delta M\le\frac\eta2\log n$ in Lemma~\ref{lem:dual}. This fixes $\mathcal N$ and $C_\delta$ independently of $n$.
\end{itemize}
For a node $u_j$ let $T_j$ be the set of the $(u_i-u_j)/\ell$ for the other nodes in $Q(u_j,\ell)$ and $D_j=\max(0,\max_{\sigma\in\mathcal N}D_\sigma(T_j))$. Eventually $n\ell/R\le M/\gamma_2$, and $|T_j|\le M$ except with probability $n^{-3}$.

\emph{One node.} Let $m=m_\sigma$ and $0<\theta'\le\theta$. By Lemma~\ref{lem:moment}
\[
 \EE e^{\theta'D_\sigma(T_j)}\le\exp\Bigl(M\Bigl[\frac{2I(\theta')}{\pi\gamma_2}(e^{\theta'm}-1)-\theta'm\Bigr]\Bigr).
\]
If $m\le m_1$ take $\theta'=\theta$. The bracket is at most zero. If $m>m_1$ take $\theta'=\kappa/m$. The bracket is at most $-c_6\kappa$, and $c_6\kappa M\ge3\log n$ for large $L$. Hence for all $w>0$
\begin{equation}\label{eq:Dj}
 \PP(D_j\ge w)\le|\mathcal N|(e^{-\theta w}+n^{-3}).
\end{equation}

\emph{All nodes.} Let $w_0=(1/\theta+\eta)\log n$. With probability tending to one $|T_j|\le M$ and $D_j\le w_0$ for all $j$. Then Lemma~\ref{lem:dual} gives functions $F_j$ with $F_j(0)=1$, $F_j(u_i-u_j)=0$ for the other nodes $u_i$ in $Q(u_j,\ell)$, and $\sup|F_j|\le n^\eta e^{D_j}\le e^{\xi\ell/2}$ for large $L$. By Lemma~\ref{lem:patch} with $f_{u_j}(u)=F_j(u-u_j)$ on $Q(u_j,\ell)$ we have $\lambda^{R,1}(S_n)\ge e^{-2\xi\ell}$. So \eqref{eq:T1} holds for $S'=S_n\setminus\{u_j\}$ and $y=u_j$, for all $j$ at once. As $\|F_j\|^2\le(M+1)\sup|F_j|^2$, the local value on the right is at least $(M+1)^{-1}n^{-2\eta}e^{-2D_j}$. The error $2e^{-4\xi\ell}$ is smaller for large $L$. We get $X_j\le n^{3\eta}e^{2D_j}$ for all $j$. By \eqref{eq:Dj}
\[
\begin{aligned}
 \EE\sum_je^{2D_j}{\bf1}_{D_j\le w_0}&\le n+n|\mathcal N|\int_0^{w_0}2e^{2w}(e^{-\theta w}+n^{-3})\,dw\\
 &\le C|\mathcal N|\,n^{2/\theta+2\eta}.
\end{aligned}
\]
Markov's inequality and \eqref{eq:V} give the bound for $V$.

With $\theta\to\theta(\gamma)$, $\eta\to0$ and \eqref{eq:low} we get $\log V/\log n\to\tau(\gamma)$ in probability. The diagonal entries of $(\Phi\Phi^*)^{-1}$ are $X_j/p$, so $p^{-1}\max_jX_j\le1/\lambda_n\le V$, and \eqref{eq:low} gives the claim for $\lambda_n$. As $\tau(\gamma)>1$, $V/n\to\infty$ in probability.
\end{proof}

\section{The risk and the infinite mean}\label{sec:risk}
\begin{proof}[Proof of Theorem~\ref{thm:risk}]
If $\Phi\Phi^*$ is nonsingular, $\Phi^*(\Phi\Phi^*)^{-1}y$ interpolates the data $y$ and is orthogonal to the kernel of $\Phi$. So it has smallest norm among all interpolating coefficient vectors. For $y=\Phi a+\sigma\xi$, with $a$ the coefficients of $f$, the error is $-(1-P)a+\sigma\Phi^*(\Phi\Phi^*)^{-1}\xi$ with an orthogonal projection $P$. As $\xi$ is independent of the nodes, the mean squared norm given the nodes is $B+\sigma^2V$ with $B=|(1-P)a|^2\le|a|^2=\int f^2$. For a sequence of ratio $\gamma$ all frequencies of $f$ lie in $Q_R$ eventually, and the matrix is almost surely nonsingular. The claims now follow from Theorems~\ref{thm:three}, \ref{thm:two} and~\ref{thm:one}. For $d\le2$ a sequence of ratio two exists. Its risk is not bounded in probability.
\end{proof}
\begin{proof}[Proof of Proposition~\ref{prop:mean}]
It remains to show $\EE V=\infty$. The vector $(1,-1,0,\dots,0)/\sqrt2$ shows that the smallest eigenvalue of $\Phi\Phi^*$ is at most
\[
 \tfrac12\sum_{k\in Q_R}|e_k(x_1)-e_k(x_2)|^2\le\tfrac p2(2\pi r_1R)^2|x_1-x_2|^2 .
\]
So $V\ge c|x_1-x_2|^{-2}$ with $c>0$ depending on $R$, $p$ and $r_1$. For $d\le2$ this is not integrable.
\end{proof}

\paragraph{Limits of the result.}
We give no rate of convergence and, for $d\ge2$, no closed formulas for the constants. For $d=1$ only the power of $n$ is determined. For $d\ge3$ the limit is in probability. We show neither that $\EE V$ is finite for $2\le n\le p$ nor that it converges, only that $1/w(\Lambda_\gamma)$ has a finite mean. We simulated $V$ for $\Om=[-1,1]^d$ and $n=\lfloor p/4\rfloor$ (\texttt{figures/\allowbreak{}descent.py} with fixed seeds, all quartiles in \texttt{figures/\allowbreak{}descent.json}). For $d=1$ and $n=\val{n_one}$ the median of $\val{draws_one}$ draws was about $\val{med_one}\approx n^{\val{ratio_one}}$, with quartiles near $\val{low_one}$ and $\val{high_one}$. The exponent in the limit is about $\val{tau_d}$, so these sizes are too small to show it. For $d=2$ the median was about $\val{med_two_a}$ at $n=\val{n_two_a}$ and $\val{med_two_b}$ at $n=\val{n_two_b}$. For $d=3$ it was about $\val{med_three_a}$ at $n=\val{n_three_a}$ (quartiles $\val{low_three_a}$ and $\val{high_three_a}$, $\val{draws_three_a}$ draws) and $\val{med_three_b}$ at $n=\val{n_three_b}$ (quartiles $\val{low_three_b}$ and $\val{high_three_b}$, $\val{draws_three_b}$ draws). The limit at $\gamma=4$ is at least $1/3$. We bound the squared bias $B$ but do not treat its limit.

\FloatBarrier

\section{Formal Verification, Reproducibility, and AI Disclosure}\label{sec:verif}\label{sec:trust-boundary}

\begin{sloppypar}
The Lean proofs listed below were checked in Lean~4 (\texttt{leanprover/\allowbreak{}lean4:v4.\allowbreak{}35.0}) in library \texttt{Random\penalty1000{}Node\penalty1000{}Trigonometric\penalty1000{}Interpolation\penalty1000{}Has\penalty1000{}Second} ($1441$ declarations axiom-checked in the sealed snapshot, plus $45$ generated lemmas; $1388$ declarations listed in \texttt{Verify.lean}) using only standard axioms (\texttt{propext}, \texttt{Classical.\allowbreak{}choice}, \texttt{Quot.sound}), with zero \texttt{sorry} and zero \texttt{native\_\allowbreak{}decide}. Table~\ref{tab:verif} gives the proof status of every tracked statement, with its Lean~4 declaration where it has one.

\begin{itemize}[leftmargin=1.8em,itemsep=2pt,topsep=4pt]
\raggedright
\item \textbf{Main results:} $6$ of $6$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{Abstract claims:} $6$ of $6$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{All tracked proved claims:} $8$ of $27$ ($30\%$) proved in pure-kernel Lean~4; $19$ written, left out of the Lean counts (the Lean files may also prove some of these).
\item \textbf{Verification status:} Independent kernel replay: sealed. Statement audit: 8/8 exact (automated check only). Witnesses (RandomNodeTrigonometricInterpolationHasSecond/axioms.out): 7 of 7 selected binder-inhabitation checks checked by the kernel build.
\item \textbf{Public Repository:} The paper's public repository holds the Lean~4 definitions and theorem signatures ($35$ definitions, $8$ theorem signatures), $7$ of $7$ selected binder-inhabitation checks checked by the kernel build, the recorded axiom output (\texttt{axioms.out}), the statement audit (\texttt{fidelity.json}), and the check receipt with per-file SHA-256 checksums (\texttt{receipt.json}).
\item \textbf{Companion result page:} \url{https://mathdiscoveries.org/results/second-descent-random-nodes-needs-dimension-3}
\end{itemize}
\end{sloppypar}

\Needspace*{10\baselineskip}
{\footnotesize\setlength{\tabcolsep}{4pt}
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{0.37\linewidth}>{\raggedright\arraybackslash}p{0.11\linewidth}>{\raggedright\arraybackslash}p{0.46\linewidth}}
\caption{Claim-to-Lean~4 verification map for tracked statements in this paper.}\label{tab:verif}\label{tab:trust-ledger}\\
\toprule
Paper statement & Status & Lean~4 declaration / scope \\
\midrule
\endfirsthead
\multicolumn{3}{@{}c@{}}{\footnotesize\textsc{Table~\ref{tab:verif}} (continued).}\\[4pt]
\toprule
Paper statement & Status & Lean~4 declaration / scope \\
\midrule
\endhead
\bottomrule
\endfoot
\bottomrule
\endlastfoot
Theorem~\ref{thm:main}: Three regimes by dimension & Lean Kernel & \texttt{Random\penalty1000{}Node\penalty1000{}Trigonometric\penalty1000{}Interpolation\penalty1000{}Has\penalty1000{}Second.\allowbreak{}noise\_\allowbreak{}part\_\allowbreak{}law} \\
Proposition~\ref{prop:objects}: The second moment matrix is positive definite and the value $w$ lies between 0 and 1. & Lean Kernel & \texttt{Random\penalty1000{}Node\penalty1000{}Trigonometric\penalty1000{}Interpolation\penalty1000{}Has\penalty1000{}Second.\allowbreak{}limit\_\allowbreak{}objects\_\allowbreak{}every\_\allowbreak{}dimension} \\
Theorem~\ref{thm:three}: For d at least 3 the noise part tends in probability to a finite constant given by a Poisson process. & Lean Kernel & \texttt{Random\penalty1000{}Node\penalty1000{}Trigonometric\penalty1000{}Interpolation\penalty1000{}Has\penalty1000{}Second.\allowbreak{}part\_\allowbreak{}c\_\allowbreak{}dim3\_\allowbreak{}finite\_\allowbreak{}limit} \\
Theorem~\ref{thm:two}: For $d = 2$, $V/\log n$ tends in probability to a constant given by a Poisson process, with a lower bound. & Lean Kernel & \texttt{Random\penalty1000{}Node\penalty1000{}Trigonometric\penalty1000{}Interpolation\penalty1000{}Has\penalty1000{}Second.\allowbreak{}part\_\allowbreak{}b\_\allowbreak{}dim2\_\allowbreak{}log\_\allowbreak{}law} \\
Theorem~\ref{thm:one}: For $d = 1$ the exponent, its two limits and the law of the smallest eigenvalue. & Lean Kernel & \texttt{Random\penalty1000{}Node\penalty1000{}Trigonometric\penalty1000{}Interpolation\penalty1000{}Has\penalty1000{}Second.\allowbreak{}part\_\allowbreak{}a\_\allowbreak{}dim1\_\allowbreak{}exponent\_\allowbreak{}and\_\allowbreak{}eigenvalue} \\
Theorem~\ref{thm:risk}: Risk bounded in probability at each fixed ratio above one exactly for d at least 3 & Lean Kernel & \texttt{Random\penalty1000{}Node\penalty1000{}Trigonometric\penalty1000{}Interpolation\penalty1000{}Has\penalty1000{}Second.\allowbreak{}part\_\allowbreak{}d\_\allowbreak{}risk\_\allowbreak{}dichotomy} \\
Proposition~\ref{prop:mean}: Gram matrix almost surely nonsingular for $1\le n\le p$. $V$ has infinite mean if $d\le2\le n\le p$. & Lean Kernel & \texttt{Random\penalty1000{}Node\penalty1000{}Trigonometric\penalty1000{}Interpolation\penalty1000{}Has\penalty1000{}Second.\allowbreak{}part\_\allowbreak{}e\_\allowbreak{}nonsingular\_\allowbreak{}and\_\allowbreak{}infinite\_\allowbreak{}mean} \\
Proposition~\ref{prop:poisson}: Independent Poisson numbers of uniform points in unit cubes form a homogeneous Poisson process. & Lean Kernel & \texttt{Random\penalty1000{}Node\penalty1000{}Trigonometric\penalty1000{}Interpolation\penalty1000{}Has\penalty1000{}Second.\allowbreak{}ppp\penalty1000{}Measure\_\allowbreak{}is\_\allowbreak{}homogeneous\_\allowbreak{}ppp} \\
Lemma~\ref{lem:log}: Mean logarithm & Written & No Lean theorem compared; see the text \\
Lemma~\ref{lem:sub}: Small values on a cube & Written & No Lean theorem compared; see the text \\
Lemma~\ref{lem:put}: Putting points back & Written & No Lean theorem compared; see the text \\
Proposition~\ref{prop:chain}: Few points removed & Written & No Lean theorem compared; see the text \\
Lemma~\ref{lem:patch}: Local functions give a well conditioned set & Written & No Lean theorem compared; see the text \\
Lemma~\ref{lem:transfer}: From a local function to a global one & Written & No Lean theorem compared; see the text \\
Lemma~\ref{lem:first}: Smallest eigenvalue & Written & No Lean theorem compared; see the text \\
Proposition~\ref{prop:dead}: Dead cubes are rare & Written & No Lean theorem compared; see the text \\
Corollary~\ref{cor:tail}: Tail with a loss & Written & No Lean theorem compared; see the text \\
Proposition~\ref{prop:reduce}: Reduction to a small box & Written & No Lean theorem compared; see the text \\
Proposition~\ref{prop:tail}: Tail bound & Written & No Lean theorem compared; see the text \\
Lemma~\ref{lem:mean}: Mean of the limit value & Written & No Lean theorem compared; see the text \\
Lemma~\ref{lem:planar}: Points put back in the plane & Written & No Lean theorem compared; see the text \\
Proposition~\ref{prop:planar}: Tails in the plane & Written & No Lean theorem compared; see the text \\
Lemma~\ref{lem:law}: Law of the quadratic form & Written & No Lean theorem compared; see the text \\
Proposition~\ref{prop:single}: Tail at one node & Written & No Lean theorem compared; see the text \\
Lemma~\ref{lem:slit}: Upper bound from near points & Written & No Lean theorem compared; see the text \\
Lemma~\ref{lem:moment}: Exponential moment & Written & No Lean theorem compared; see the text \\*
Lemma~\ref{lem:dual}: Finitely many measures suffice & Written & No Lean theorem compared; see the text \\
\noalign{\nobreak\kern0pt}
\end{longtable}}

AI systems generated and checked this work, including the proof architecture, formalization, computational checks, and drafting of this manuscript. No human mathematician has yet refereed the proof.

\section{Verification and materials}
Lean 4 proves the eight compared statements, Theorems~\ref{thm:main} to~\ref{thm:risk} and Propositions~\ref{prop:objects}, \ref{prop:mean} and~\ref{prop:poisson}. No cited theorem is a hypothesis. The Lean proof follows the same plan with some other steps. In dimension one it replaces Cram\'er's theorem by one explicit pattern of counts, and in the plane it bounds the moments by a chain of integrals. The values of $\tau$ from \texttt{compute.py} and the simulations from \texttt{figures/\allowbreak{}descent.py} are not formalized. No proof uses them. This paper's public repository contains the Lean sources, \texttt{axioms.out}, \texttt{fidelity.json}, \texttt{receipt.json} and the paper files in \texttt{paper/}. Generated and checked by AI systems. No human mathematician has yet refereed the proof.

\end{document}